\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{K}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ob}[1]{\texttt{#1}}
\newcommand{\Uq}{U_q(\mathfrak f_4)}
\newcommand{\CF}{\cC(F_4,4)}

\newcommand{\kk}{k}
\newcommand{\Lf}{K^{+}}
\newcommand{\Kt}{\Q(\zeta_{13})}

\usepackage{tikz}
\newcommand{\Tab}{\mathcal B}
\title[Lifting Gannon's symmetry at $F_4$ level four]{Lifting Gannon's symmetry at $F_4$ level four}
\author{Kim Morrison}
\date{November 2026, revised December 2026}

\begin{document}
\begin{abstract}
This paper was written by AIs under loose supervision by Kim Morrison. I hope to have a Lean formalization available soon. It probably should only be
read by other AIs.

Gannon found an automorphism $\pi$ of order four of the fusion ring of
$\CF$. We give explicit F- and R-matrices for these fusion rules and prove
that they define a modular category $\Tab$ with the dimensions, twists and
$S$-matrix of $\CF$. A comparison of two small blocks rules out a tensor
autoequivalence of $\Tab$ inducing $\pi$. The same calculation suggests
changing $q$ to $q^5$, and we construct a braided equivalence to that Galois
conjugate inducing $\pi$.

A paper contributed by Dmitri Nikshych (Hexagon 2612.05670v1) gives a vertex
operator algebra argument for existence and uniqueness of a braid-reversing
autoequivalence of $\CF$ and triviality of its braided autoequivalence group.
We prove the corresponding results for $\Tab$ independently and determine
its full tensor autoequivalence group. It has order two, generated by the
lift of $\pi^2$. We also construct the unique braided form over the cubic
subfield of $\Q(\zeta_{13})$.

We found the table by quantum group calculations over finite fields and
verified the pentagon and both hexagons exactly. We do not prove that
$\Tab$ is equivalent to the characteristic-zero quantum group category $\CF$.
\end{abstract}
\maketitle

\section{A symmetry of order four}

Gannon found a rather surprising permutation of the simple objects of $\CF$
\cite[Section~3.8]{Gannon}. It preserves every tensor product multiplicity. One of its
cycles, in Bourbaki highest weight coordinates, is
\[
  \ob{0001}\longmapsto\ob{1000}\longmapsto\ob{2000}\longmapsto\ob{0004}
       \longmapsto\ob{0001}.
\]
Write $\pi$ for Gannon's permutation, $V$ for the first object and $W$ for the second.
The ordinary representations of $F_4$ with these first two highest weights have dimensions
$26$ and $52$. At level four the two objects have the same quantum dimension.
Could a tensor autoequivalence take $V$ to $W$?

We will see why the answer suggested by our tables is no, and why a small change
to the question makes the answer yes. We take tensor functors over $\C$ to be
$\C$-linear. Throughout the paper $q=\zeta=e^{2\pi i/52}$ unless we explicitly
change the root of unity.

\subsection{Four entries of an associator}\label{sec:four}
Here is a calculation one can do by hand with a few entries of the proposed table.
It applies to \emph{any} fusion category with these fusion rules and entries. We will
come back to the existence and identification of such a category below.

For $X=V$ or $W$, consider the maps
\[
                   (X\otimes X)\otimes X\longrightarrow X.
\]
We can first fuse the two copies of $X$ on the left, or we can change parentheses
and fuse the two on the right. Each gives a basis once we choose the trivalent maps.
Indeed, $X\otimes X$ has five distinct simple summands, each appearing once. In particular $\one$ and $X$ each occur once.
Since $X$ is self-dual, rigidity gives
$\Hom(Y\otimes X,X)\cong\Hom(Y,X\otimes X)$, and similarly on the other side.
So each summand $Y$ supplies one basis vector on each side.
Here are the two trees, read from top to bottom. The label on the
internal edge is allowed to vary independently in each tree.
\begin{center}
\begin{tikzpicture}[scale=.84,baseline=(current bounding box.center)]
\foreach \offset/\sign in {0/1,5/-1}{
\begin{scope}[xshift=\offset cm,xscale=\sign]
\foreach \x in {-1.3,0,1.3}{\node at (\x,2.35) {$X$};}
\draw[thick] (-1.3,2.1)--(-.65,1.35)--(0,2.1)
             (-.65,1.35)--(0,.55)--(1.3,2.1) (0,.55)--(0,0);
\fill (-.65,1.35) circle(1.7pt) (0,.55) circle(1.7pt);
\node at (-.83,.86) {$Y$};
\node at (0,-.25) {$X$};
\end{scope}}
\end{tikzpicture}
\end{center}

Let $F_X$ express the left basis in the right basis, one row for each left
basis vector. Keep just the rows and columns indexed by the unit $\one$ and $X$,
in that order. Call this corner $B_X$ and set
\begin{equation}\label{eq:corner}
 B_X=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad r(X)=\frac{ad}{bc}\quad(bc\ne0).
\end{equation}
All the choices we made rescale rows and columns. Each scale factor occurs once
upstairs and once downstairs in $r(X)$. Moreover a tensor equivalence taking $V$ to
$W$ must take the two distinguished channels to the corresponding channels.
It would follow that $r(V)=r(W)$.

Here are the eight entries. Write $c_j=q^j+q^{-j}$ and $u=(c_4-c_6)/2$. In the bases
used in our tables we find
\begin{align}
 B_V&=\begin{pmatrix}u&u\\1&-14+13c_2-11c_4+8c_6-5c_8+2c_{10}\end{pmatrix},
 \label{eq:cornerV}\\[3pt]
 B_W&=\begin{pmatrix}u&c_{10}/2\\
 1-2c_4+3c_6-2c_8+c_{10}&-9-3c_2-3c_4+6c_6+5c_8+8c_{10}
 \end{pmatrix}.\label{eq:cornerW}
\end{align}
There is a pleasant way to compare the quotients without dividing in a number field.
Reduce the entries in $\Z[1/2,q]$ modulo $53$, sending $q$ to $2$. This is possible
because $2^{26}=-1$ and $2^4\ne1$ in $\F_{53}$, so $2$ has order $52$. We get
\[
 B_V\longmapsto\begin{pmatrix}46&46\\1&9\end{pmatrix},
 \qquad B_W\longmapsto\begin{pmatrix}46&21\\35&17\end{pmatrix}.
\]
Both denominators survive. Since $21\cdot35=46$ in $\F_{53}$, the quotients
reduce to $9$ and $17$. Thus $r(V)\ne r(W)$. This rules out $\pi$, and taking
inverses also rules out $\pi^3$.

At the chosen complex embedding we get $r(V)\approx-0.5216$ and
$r(W)\approx0.1981$. What happens if we change the quantum parameter? Write $\sigma_a$ for the
automorphism of $\Q(q)$ taking $q$ to $q^a$, with $a$ prime to $52$.
Substitution in~\eqref{eq:cornerV}--\eqref{eq:cornerW} gives the exact identity
\begin{equation}\label{eq:corner5}
                         r(W)=\sigma_5(r(V)).
\end{equation}
For instance, cross-multiply and reduce powers using
$\sum_{j=0}^{12}(-1)^jq^{2j}=0$. Since $r(V)$ is real and involves only even
powers of $q$, $\sigma_{25}$ fixes it. Thus $\sigma_5(r(W))=r(V)$.
The obstruction disappears if we take $V$ at $q$ to $W$ at $q^5$.
Of course, matching one quotient is a long way from matching all the associators.

\subsection{What the computation gives}\label{sec:scope}
There are two categories to keep track of. We use $\CF$ for the usual quantum
group category at level four. We use $\Tab$ for the complex category presented
by the matrices in this paper, once we have proved that they define one.
We computed the matrices by working with quantum group modules over finite fields
and reconstructing the coefficients as algebraic numbers. Here are the two
questions we can answer directly from the resulting numbers.

\begin{enumerate}[leftmargin=2em]
\item Do the matrices define a modular tensor category? Yes. We prove the pentagon
and both hexagons exactly. We also recover the fusion rules, dimensions, twists
and $S$-matrix of $\CF$.
\item What becomes of Gannon's symmetry? There is a braided equivalence
$\Tab\longrightarrow\sigma_5\Tab$ inducing $\pi$. Here $\sigma_a\Tab$ means that
we apply $\sigma_a$ to the defining matrices. At fixed $q$, $\pi^2$ lifts to
a tensor autoequivalence which reverses the braiding. Up to monoidal isomorphism
it is the only nonidentity tensor autoequivalence.
\end{enumerate}

\emph{Do we know that $\Tab\simeq\CF$?} The finite-field construction is our
reason for expecting this identification. Reconstructing a fraction from its
residues requires a bound on the fraction to prove uniqueness. We have bounds
for the equations satisfied by the resulting table, but we lack such bounds
for the original characteristic-zero quantum group calculation. Consequently
the claims about $\Tab$ apply to $\CF$ subject to this comparison.
In Section~\ref{sec:limits} we describe how much would suffice to check.

Morrison, Snyder and Thurston~\cite[Warning~6.104 and Remark~6.105]{MorrisonSnyderThurston}
predicted the change of parameter and the reversal, with a qualification about
specialization. Edie-Michell~\cite[Question~7.2]{EdieMichell} explained the interest
of the reversal for the extended Haagerup subfactor. A paper contributed by
Dmitri Nikshych~\cite[Theorem~1.1 and Corollary~4.3]{NikshychHexagon} gives a
different argument for reversal in $\CF$. It uses a holomorphic vertex operator
algebra of central charge $32$ with weight-one Lie algebra $(F_4)_4\oplus(F_4)_4$.
It also gives uniqueness up to monoidal natural isomorphism, a unique coherent
isomorphism from the square to the identity, and triviality of the braided
autoequivalence group. Nikshych records that he has not verified the vertex operator
algebra arguments. Our calculation uses none of those arguments.

\subsection{How much of an associator do we need?}
The full table has $54{,}881{,}076$ entries. Yet the matrices for reassociating
$(X\otimes Y)\otimes V$ contain just $399{,}516$ entries. They determine all the
others. The reason is that every simple object occurs in a tensor power of $V$,
and a pentagon lets us trade one more copy of $V$ for the next object along a path
in the fusion graph. We use the same observation to check a proposed equivalence
on only $3{,}451$ of the $58{,}740$ blocks. Checking that a proposed associator
satisfies the pentagon in the first place takes a different argument.
Section~\ref{sec:conventions} gives both arguments.

The change of parameter has an arithmetic consequence. Keeping the simple objects
labelled, we need the real subfield of $\Q(\zeta_{13})$ for the associator and
all of $\Q(\zeta_{13})$ for the braiding. Allow the Galois group to permute the
objects and we can work over a cubic field. Three of the simple objects then have
quaternion division algebras as endomorphism algebras. We explain where they come
from in Section~\ref{sec:forms}.

We first prove the results from the table. We return to the quantum group
construction in Section~\ref{sec:construction}. Readers wishing to use the
matrices can find the file conventions and worked examples in
Appendix~\ref{sec:data}.

\section{The quantum group and its fusion graph}\label{sec:category}

The first piece of information we need about $\CF$ is a list of the summands
of $X\otimes V$ for each simple $X$. We spell out the root convention because
a factor of two here changes the order of the root of unity in the formulas below.

\subsection{Root data}
We use Bourbaki's numbering of the simple roots of $F_4$~\cite{Bourbaki}: $\alpha_1,\alpha_2$
long and $\alpha_3,\alpha_4$ short, with Cartan matrix
\[
\bigl(\langle\alpha_j,\alpha_i^\vee\rangle\bigr)_{i,j}=
\begin{pmatrix}2&-1&0&0\\-1&2&-1&0\\0&-2&2&-1\\0&0&-1&2\end{pmatrix}.
\]
Weights are written by their Dynkin labels $\lambda=(\lambda_1,\lambda_2,\lambda_3,\lambda_4)$,
$\lambda_i=\langle\lambda,\alpha_i^\vee\rangle$, and in the data files as strings such as
\ob{0011}. The invariant form is normalised so that \emph{short} roots have squared length $2$; then long
roots have squared length $4$, and $(\lambda,\mu)\in\Z$ for all integral weights because the weight and root lattices coincide. The
Weyl vector is $\rho=(1,1,1,1)$, the highest root is $\theta=(1,0,0,0)$, the comarks are
$(2,3,2,1)$, and the dual Coxeter number is $h^\vee=9$. There are $24$ positive roots.

\subsection{The root of unity}
Let $k=4$, so $k+h^\vee=13$, and let $q$ be a primitive root of unity of order
$\ell=2\cdot2\cdot13=52$ (twice the lacing number times $k+h^\vee$). Over $\C$ we take
$q=\zeta=e^{2\pi i/52}$; the other primitive $52$nd roots give the Galois conjugate categories
(Section~\ref{sec:fields}). With our normalisation of the form, $K_i$ acts on a weight space of
weight $\mu$ by $q^{(\alpha_i,\mu)}$, so $q_i=q^{(\alpha_i,\alpha_i)/2}$ is $q$ for short and
$q^2$ for long simple roots. In the conventions of Rowell's survey~\cite{Rowell}, where the form is normalised in the same way and
$q^2$ is a primitive $\ell'$-th root of unity, this is the uniform case $\ell'=26$, $m=2\mid\ell'$, at
$q=e^{\pi i/26}$ (Section~\ref{sec:unitarity}).

\subsection{The category}
Let $\cC$ be the category of tilting modules of $\Uq$ at $q$ (with divided powers), modulo the
tensor ideal generated by the indecomposable tilting modules of quantum dimension zero. By
Andersen~\cite{Andersen92} and Andersen and Paradowski~\cite{AndersenParadowski} (see the account
in~\cite[Section~3]{Rowell}, which we follow), $\cC$ is a semisimple ribbon category whose simple
objects are labelled by the dominant weights $\lambda$ in the open fundamental alcove
\[
\{\lambda\ \text{dominant}:(\lambda+\rho,\theta)<26\}
=\{\lambda:2\lambda_1+3\lambda_2+2\lambda_3+\lambda_4\le4\},
\]
that is, the integrable highest weights of level at most $4$; by Kazhdan and
Lusztig~\cite{KazhdanLusztigI,KazhdanLusztigII,KazhdanLusztigIII,KazhdanLusztigIV} and
Finkelberg~\cite{Finkelberg} it is equivalent to the category of level $4$ integrable modules of
the affine Lie algebra of type $F_4^{(1)}$. We write $\CF$ for it. There are $16$ simple objects.
Their quantum dimensions and twists are
\begin{equation}\label{eq:qdim}
d_\lambda=\prod_{\alpha>0}\frac{[(\lambda+\rho,\alpha)]}{[(\rho,\alpha)]},\qquad
[n]=\frac{q^n-q^{-n}}{q-q^{-1}},\qquad
\theta_\lambda=q^{(\lambda,\lambda+2\rho)}=e^{2\pi ih_\lambda},
\end{equation}
with conformal weights $h_\lambda=(\lambda,\lambda+2\rho)/52$. All $(\lambda,\lambda+2\rho)$ are even,
so the twists lie in $\mu_{26}$. The central charge is
$c=k\dim\mathfrak f_4/(k+h^\vee)=4\cdot52/13=16$, and the global dimension is
$\mathcal D^2=\sum_\lambda d_\lambda^2\approx7402.7940133506$, $\mathcal D\approx86.0394910105$.
Table~\ref{tab:objects} lists the simple objects (\file{exact\_checks.py}).

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{rlrrlrl}
\toprule
& $\lambda$ & $\dim L(\lambda)$ & $d_\lambda$ & $h_\lambda$ & depth & $v_{13}(d_\lambda)$ \\
\midrule
0 & \ob{0000} & 1 & 1 & 0 & 0 & 0 \\
1 & \ob{0001} & 26 & 7.3021868179 & 6/13 & 1 & 0 \\
2 & \ob{0002} & 324 & 18.3587793437 & 1 & 2 & 0 \\
3 & \ob{0010} & 273 & 19.3587793437 & 12/13 & 2 & 0 \\
4 & \ob{1000} & 52 & 7.3021868179 & 9/13 & 2 & 0 \\
5 & \ob{0003} & 2652 & 19.3587793437 & 21/13 & 3 & 0 \\
6 & \ob{0011} & 4096 & 43.0197455053 & 3/2 & 3 & 2/3 \\
7 & \ob{0100} & 1274 & 19.3587793437 & 18/13 & 3 & 0 \\
8 & \ob{1001} & 1053 & 26.6609661616 & 16/13 & 3 & 0 \\
9 & \ob{0004} & 16302 & 7.3021868179 & 30/13 & 4 & 0 \\
10 & \ob{0012} & 34749 & 26.6609661616 & 28/13 & 4 & 0 \\
11 & \ob{0020} & 19448 & 19.3587793437 & 27/13 & 4 & 0 \\
12 & \ob{0101} & 19278 & 25.6609661616 & 2 & 4 & 0 \\
13 & \ob{1002} & 10829 & 26.6609661616 & 24/13 & 4 & 0 \\
14 & \ob{1010} & 8424 & 26.6609661616 & 23/13 & 4 & 0 \\
15 & \ob{2000} & 1053 & 7.3021868179 & 20/13 & 4 & 0 \\
\bottomrule
\end{tabular}
\medskip
\caption{The simple objects of $\CF$, in the order used in the data files. ``Depth'' is the least
$n$ with $L(\lambda)$ a summand of $V^{\otimes n}$, $V=L(\ob{0001})$. The last column is the
valuation of $d_\lambda$ at either prime of $\Q(q)$ above $13$, normalised by $v(13)=1$
(Section~\ref{sec:integrality}).}
\label{tab:objects}
\end{table}

\subsection{Fusion rules and the generator}
The fusion multiplicities $N_{XY}^Z=\dim\Hom(X\otimes Y,Z)$ are given by the Kac--Walton
formula~\cite{Walton90a,Walton90b} (see also~\cite{KacBook}): the classical tensor product
multiplicities, folded by the affine Weyl group action at level $4$ (shifted by $\rho$). We
computed them this way, and checked that they agree with the Verlinde formula applied to the
Kac--Peterson $S$-matrix~\cite{KacPeterson} and that they form an associative commutative ring
with the $d_\lambda$ as a character. Every simple object is self-dual. There are $2{,}302$ triples
with $N_{XY}^Z\ne0$, and the largest multiplicity is
$N_{\ob{0011},\ob{0011}}^{\ob{0011}}=10$.

Let $V=L(\ob{0001})$ be the $26$-dimensional module. Table~\ref{tab:graph} gives $X\otimes V$ for
every simple $X$, that is, the fusion graph of $V$. All multiplicities are $1$ except the two
loops at \ob{0011} and \ob{0012}, of multiplicity $2$. Every simple object occurs in $V^{\otimes4}$
(the depths are in Table~\ref{tab:objects}). In particular
\[
V\otimes V=\one\oplus V\oplus L(\ob{0002})\oplus L(\ob{0010})\oplus L(\ob{1000}),
\]
of dimensions $676=1+26+324+273+52$, where the first three summands lie in $S^2V$ and the last
two in $\Lambda^2V$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{ll}
\toprule
$X$ & $X\otimes V$ \\
\midrule
\ob{0000} & \ob{0001} \\
\ob{0001} & \ob{0000} + \ob{0001} + \ob{0002} + \ob{0010} + \ob{1000} \\
\ob{0002} & \ob{0001} + \ob{0002} + \ob{0010} + \ob{0003} + \ob{0011} + \ob{1001} \\
\ob{0010} & \ob{0001} + \ob{0002} + \ob{0010} + \ob{1000} + \ob{0011} + \ob{0100} + \ob{1001} \\
\ob{1000} & \ob{0001} + \ob{0010} + \ob{1001} \\
\ob{0003} & \ob{0002} + \ob{0003} + \ob{0011} + \ob{0004} + \ob{0012} + \ob{1002} \\
\ob{0011} & \ob{0002} + \ob{0010} + \ob{0003} + 2\,\ob{0011} + \ob{0100} + \ob{1001} + \ob{0012} + \ob{0020} + \ob{0101} + \ob{1002} + \ob{1010} \\
\ob{0100} & \ob{0010} + \ob{0011} + \ob{1001} + \ob{0101} + \ob{1010} \\
\ob{1001} & \ob{0002} + \ob{0010} + \ob{1000} + \ob{0011} + \ob{0100} + \ob{1001} + \ob{1002} + \ob{1010} + \ob{2000} \\
\ob{0004} & \ob{0003} + \ob{0004} + \ob{0012} \\
\ob{0012} & \ob{0003} + \ob{0011} + \ob{0004} + 2\,\ob{0012} + \ob{0020} + \ob{0101} + \ob{1002} \\
\ob{0020} & \ob{0011} + \ob{0012} + \ob{0020} + \ob{0101} + \ob{1010} \\
\ob{0101} & \ob{0011} + \ob{0100} + \ob{0012} + \ob{0020} + \ob{0101} + \ob{1002} + \ob{1010} \\
\ob{1002} & \ob{0003} + \ob{0011} + \ob{1001} + \ob{0012} + \ob{0101} + \ob{1002} + \ob{1010} \\
\ob{1010} & \ob{0011} + \ob{0100} + \ob{1001} + \ob{0020} + \ob{0101} + \ob{1002} + \ob{1010} + \ob{2000} \\
\ob{2000} & \ob{1001} + \ob{1010} \\
\bottomrule
\end{tabular}
\medskip
\caption{The fusion graph of $V=\ob{0001}$: the decomposition of $X\otimes V$ in $\CF$.}
\label{tab:graph}
\end{table}

\section{Changing parentheses and crossing strands}\label{sec:conventions}

The corner calculation in Section~\ref{sec:four} involved only one-dimensional
spaces. Now take $A=\ob{0011}$. Table~\ref{tab:graph} tells us that $A$ occurs
twice in $A\otimes V$. A path through that summand must record \emph{which}
of two basis maps $A\otimes V\to A$ we used. Changing that basis can mix rows,
so the cancellation in~\eqref{eq:corner} need no longer work.

\subsection{Two bases for a space of maps}
We follow the terminology of~\cite{EGNO,BakalovKirillov}. Let $\cC$ be a semisimple $k$-linear monoidal
category over a field $k$ of characteristic zero, with simple unit $\one$, finitely many simple
objects up to isomorphism and $\End(X)=k$ for simple $X$. Fix representatives
$\mathrm{Irr}(\cC)$, and for simple $X,Y,Z$ a basis $\phi^{XY\to Z}_i$, $0\le i<N_{XY}^Z$, of
$\Hom(X\otimes Y,Z)$ (the \emph{fusion maps}). For readability we suppress associators and unitors in composites.
The right side of the next formula is precomposed with the associator
$(X\otimes Y)\otimes W\to X\otimes(Y\otimes W)$.
Semisimplicity gives two bases of $\Hom((X\otimes Y)\otimes W,T)$.

\begin{definition}\label{def:F}
For simple $X,Y,W,T$, the \emph{F-matrix} $F[X,Y,W,T]$ is defined by
\begin{equation}\label{eq:F}
\phi^{ZW\to T}_j\circ(\phi^{XY\to Z}_i\otimes\id_W)
=\sum_{Z',k,l} F[X,Y,W,T]_{(Z,i,j),(Z',k,l)}\;
\phi^{XZ'\to T}_l\circ(\id_X\otimes\phi^{YW\to Z'}_k).
\end{equation}
Rows are labelled by triples $(Z,i,j)$ with $i<N_{XY}^Z$, $j<N_{ZW}^T$, and columns by triples
$(Z',k,l)$ with $k<N_{YW}^{Z'}$, $l<N_{XZ'}^T$.
\end{definition}

We call $X,Y,W$ the first, second and third inputs (or legs) and $T$
the output. The matrix $F_X$ in Section~\ref{sec:four} is $F[X,X,X,X]$.

\subsection{Five bases and a pentagon}
For four inputs there are five ways to put in parentheses. Fix an output $E$.
At each vertex of the diagram take the basis obtained by fusing in the indicated
order. Each arrow changes one pair of parentheses. We read a path from left to
right in the corresponding matrix product.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small},>=stealth]
\node (l) at (-4,0) {$((AB)C)D$};
\node (m) at (0,1.1) {$(AB)(CD)$};
\node (r) at (4,0) {$A(B(CD))$};
\node (u) at (-2.2,-1.45) {$(A(BC))D$};
\node (v) at (2.2,-1.45) {$A((BC)D)$};
\draw[->] (l) -- node[above] {$M_1$} (m);
\draw[->] (m) -- node[above] {$M_2$} (r);
\draw[->] (l) -- node[below left] {$N_1$} (u);
\draw[->] (u) -- node[below] {$N_2$} (v);
\draw[->] (v) -- node[below right] {$N_3$} (r);
\end{tikzpicture}
\end{center}
For example, $M_2$ leaves the fusion of $C$ with $D$ alone. On the summand
where these fuse to $R$ by the $k$-th map, it is $F[A,B,R,E]$.
We will use this particular arrow to compute new blocks.

\begin{proposition}\label{prop:pentagon}
For all simple $A,B,C,D,E$, all $P,Q,R,S$ and all indices,
\begin{multline}\label{eq:pentagon}
\sum_{l} F[P,C,D,E]_{(Q,i_2,i_3),(R,k,l)}\,F[A,B,R,E]_{(P,i_1,l),(S,m,n)} \\
=\sum_{T,a,b,c} F[A,B,C,Q]_{(P,i_1,i_2),(T,a,b)}\,F[A,T,D,E]_{(Q,b,i_3),(S,c,n)}\,
F[B,C,D,S]_{(T,a,c),(R,k,m)}.
\end{multline}
\end{proposition}

\begin{proof}
Both sides are the coefficient of the basis vector
$\phi^{AS\to E}_n\circ(\id_A\otimes\phi^{BR\to S}_m)\circ(\id_{A\otimes B}\otimes\phi^{CD\to R}_k)$
of $\Hom(A\otimes B\otimes C\otimes D,E)$ in the expansion of
$v=\phi^{QD\to E}_{i_3}\circ(\phi^{PC\to Q}_{i_2}\otimes\id_D)\circ(\phi^{AB\to P}_{i_1}\otimes\id_{C\otimes D})$.
For the left hand side, apply~\eqref{eq:F} to the first two factors of $v$ (with
$(X,Y,W,T)=(P,C,D,E)$), use the interchange law to move $\phi^{AB\to P}_{i_1}$ past
$\phi^{CD\to R}_k$, and apply~\eqref{eq:F} with $(A,B,R,E)$. For the right hand side, apply~\eqref{eq:F}
with $(A,B,C,Q)$, then with $(A,T,D,E)$, and finally, inside the second tensor factor, with
$(B,C,D,S)$.
\end{proof}

In matrix form, for fixed $A,B,C,D,E$ consider the five label sets
\begin{align*}
I_0&=\{(P,i_1,Q,i_2,i_3)\},& I_1&=\{(P,i_1,R,k,l)\},& I_2&=\{(R,k,S,m,n)\},\\
J_1&=\{(T,a,b,Q,i_3)\},& J_2&=\{(T,a,S,c,n)\},
\end{align*}
indexing the bases of $\Hom(A\otimes B\otimes C\otimes D,E)$ for the bracketings
$((AB)C)D$, $(AB)(CD)$, $A(B(CD))$, $(A(BC))D$ and $A((BC)D)$, all of the same size
$n_{ABCDE}=\dim\Hom(A\otimes B\otimes C\otimes D,E)$. Then~\eqref{eq:pentagon} says
\begin{equation}\label{eq:pentagon-matrix}
M_1M_2=N_1N_2N_3,
\end{equation}
where $M_1=\bigoplus_{P,i_1}F[P,C,D,E]$ ($I_0\to I_1$), $M_2=\bigoplus_{R,k}F[A,B,R,E]$
($I_1\to I_2$), $N_1=\bigoplus_{Q,i_3}F[A,B,C,Q]$ ($I_0\to J_1$), $N_2=\bigoplus_{T,a}F[A,T,D,E]$
($J_1\to J_2$) and $N_3=\bigoplus_{S,n}F[B,C,D,S]$ ($J_2\to I_2$), each a block diagonal matrix
with the identity on the multiplicity indices that are not acted on. We call
$(A,B,C,D,E)$ a \emph{five-tuple}; $D$ is its fourth object. There are $1{,}030{,}051$ five-tuples
with $n_{ABCDE}\ne0$ for $\CF$, and $n_{ABCDE}$ reaches $19{,}900$.

\subsection*{Gauge}
A change of fusion maps $\tilde\phi^{XY\to Z}_i=\sum_ag^{XY}_Z[i,a]\phi^{XY\to Z}_a$, with
$g^{XY}_Z$ invertible, changes $F[X,Y,W,T]$ to $G_LF[X,Y,W,T]G_R^{-1}$, with $G_L$ and $G_R$
block diagonal matrices assembled from tensor products of the $g$'s on the two label sets, and
preserves the pentagon equation. In particular, if all four multiplicity spaces involved are one
dimensional,
\begin{equation}\label{eq:gauge-scalar}
\tilde F[X,Y,W,T]_{(Z,0,0),(Z',0,0)}=\frac{g^{XY}_Zg^{ZW}_T}{g^{YW}_{Z'}g^{XZ'}_T}\,
F[X,Y,W,T]_{(Z,0,0),(Z',0,0)} .
\end{equation}

\subsection*{R-symbols and hexagons}
If $\cC$ is braided with braiding $c_{X,Y}:X\otimes Y\to Y\otimes X$, the R-matrices are
defined by
\begin{equation}\label{eq:R}
\phi^{YX\to Z}_j\circ c_{X,Y}=\sum_iR[X,Y,Z]_{j,i}\,\phi^{XY\to Z}_i ,
\end{equation}
square matrices of size $N_{XY}^Z=N_{YX}^Z$. Write $\bar F$ for the inverse of an F-matrix. The two
hexagon axioms, for $c_{X,Y\otimes W}$ and for $c_{X\otimes Y,W}$, become the following
identities, for all simple $X,Y,W,T$ and all indices (for the first, all $Z,k,l$ and
$Z'',k'',l''$; for the second, all $Z,i,l$ and $V',s',t$):
\begin{multline}\label{eq:H1}
\sum_{\substack{U,m,m',n\\V',s,s',t}}F[Y,W,X,T]_{(Z,k,l),(U,m,n)}\,R[X,W,U]_{m,m'}\,
\bar F[Y,X,W,T]_{(U,m',n),(V',s,t)}\\
\cdot R[X,Y,V']_{s,s'}\,F[X,Y,W,T]_{(V',s',t),(Z'',k'',l'')}
=\delta_{ZZ''}\delta_{kk''}\,R[X,Z,T]_{l,l''},
\end{multline}
\begin{multline}\label{eq:H2}
\sum_jR[Z,W,T]_{l,j}\,F[X,Y,W,T]_{(Z,i,j),(V',s',t)}\\
=\sum_{U,m,m',n,s}\bar F[W,X,Y,T]_{(Z,i,l),(U,m,n)}\,R[X,W,U]_{m,m'}\\
\cdot F[X,W,Y,T]_{(U,m',n),(V',s,t)}\,R[Y,W,V']_{s,s'}.
\end{multline}

\begin{proof}[Derivation]
For~\eqref{eq:H2}, take the basis vector
$\phi^{WZ\to T}_l\circ(\id_W\otimes\phi^{XY\to Z}_i)$ in
$\Hom(W\otimes X\otimes Y,T)$. Precompose it with each side of
$c_{X\otimes Y,W}=(c_{X,W}\otimes\id_Y)\circ(\id_X\otimes c_{Y,W})$. By naturality, the left side gives
$\phi^{WZ\to T}_l\circ c_{Z,W}\circ(\phi^{XY\to Z}_i\otimes\id_W)
=\sum_jR[Z,W,T]_{l,j}\,\phi^{ZW\to T}_j\circ(\phi^{XY\to Z}_i\otimes\id_W)$, which we expand
by~\eqref{eq:F}. For the right side, rewrite the basis vector in the left-bracketed basis with
$\bar F[W,X,Y,T]$, compose with $c_{X,W}\otimes\id_Y$ using~\eqref{eq:R}, expand with
$F[X,W,Y,T]$, and compose with $\id_X\otimes c_{Y,W}$ using~\eqref{eq:R} again. Comparing
coefficients of $\phi^{XV'\to T}_t\circ(\id_X\otimes\phi^{YW\to V'}_{s'})$ gives~\eqref{eq:H2}.
For~\eqref{eq:H1}, compose $c_{X,Y\otimes W}=(\id_Y\otimes c_{X,W})\circ(c_{X,Y}\otimes\id_W)$
followed by $\phi^{ZX\to T}_l\circ(\phi^{YW\to Z}_k\otimes\id_X)$; naturality gives
$\sum_{l''}R[X,Z,T]_{l,l''}\,\phi^{XZ\to T}_{l''}\circ(\id_X\otimes\phi^{YW\to Z}_k)$ on one side,
and the other side is expanded with $F[Y,W,X,T]$, $R[X,W,\cdot]$, $\bar F[Y,X,W,T]$,
$R[X,Y,\cdot]$ and $F[X,Y,W,T]$ in turn.
\end{proof}

For the verification we use the equivalent forms without $\bar F$, in which the R-blocks on one
side are replaced by their inverses: with $P_1,P_2,P_3$ the block matrices built from the blocks
$R[X,Y,\cdot]^{-1}$, $R[X,W,\cdot]^{-1}$, $R[X,\cdot,T]^{-1}$ acting on the first, first and last
multiplicity index respectively, and $Q_4,Q_5,Q_6$ those built from $R[Y,W,\cdot]$,
$R[X,W,\cdot]$, $R[\cdot,W,T]$,
\begin{equation}\label{eq:hex-matrix}
\begin{gathered}
P_1\,F[Y,X,W,T]\,P_2=F[X,Y,W,T]\,P_3\,F[Y,W,X,T],\\
Q_5\,F[X,W,Y,T]\,Q_4=F[W,X,Y,T]\,Q_6\,F[X,Y,W,T].
\end{gathered}
\end{equation}
The first is~\eqref{eq:H1} multiplied out and inverted, the second is~\eqref{eq:H2} multiplied on
the left by $F[W,X,Y,T]$. They are equivalent to~\eqref{eq:H1},~\eqref{eq:H2} given that the
F-matrices are invertible and that the inverse R-matrices are the inverses of the R-matrices,
both of which we check.

\subsection*{Units, duals and dimensions}
In our data every F-matrix with the unit object among its first three legs is the identity under
the natural identification of labels: for $F[X,\one,W,T]$ the row $(X,0,j)$ corresponds to the
column $(W,0,j)$, for $F[X,Y,\one,T]$ the row $(T,i,0)$ to the column $(Y,0,i)$, and for
$F[\one,Y,W,T]$ the row $(Y,0,j)$ to the column $(T,j,0)$. For a self-dual simple $X$ with
$N_{XX}^\one=1$ the entry $F[X,X,X,X]_{(\one,0,0),(\one,0,0)}$ transforms
by~\eqref{eq:gauge-scalar} with the factor $g^{\one X}_X/g^{X\one}_X$, so it is invariant under
gauges that keep the unit normalisation; in a spherical category it equals $\nu_X/d_X$, with
$\nu_X$ the Frobenius--Schur indicator. In our data it is exactly $1/d_X$ for all $16$ objects
(Section~\ref{sec:verification}), so we can use the following criterion for rigidity. Once we have the spherical
structure with dimensions $d_X$, the indicator formula gives $\nu_X=1$.

\begin{proposition}\label{prop:rigid}
Let $\cC$ be a split semisimple monoidal category with simple unit, with the unit maps $\phi^{\one X\to X}_0$ and $\phi^{X\one\to X}_0$ the
canonical isomorphisms. Suppose that for every simple $X$ there is a chosen partner $X^*$, with $(X^*)^*=X$, with
$N_{XX^*}^{\one}=N_{X^*X}^{\one}=1$ and $F[X,X^*,X,X]_{(\one,0,0),(\one,0,0)}\ne0$. Then every
simple object has a left and a right dual, so $\cC$ is rigid.
\end{proposition}

\begin{proof}
Put $a=\phi^{XX^*\to\one}_0$, $b=\phi^{X^*X\to\one}_0$, and let $c$ span
$\Hom(\one,X^*\otimes X)$, which is one dimensional by semisimplicity; then $b\circ c=\beta$ is a
nonzero scalar. By~\eqref{eq:F} with $(X,Y,W,T)=(X,X^*,X,X)$,
\[
a\otimes\id_X=\sum_{Z',k,l}F[X,X^*,X,X]_{(\one,0,0),(Z',k,l)}\,
\phi^{XZ'\to X}_l\circ(\id_X\otimes\phi^{X^*X\to Z'}_k).
\]
Precompose with $\id_X\otimes c$. Since $\phi^{X^*X\to Z'}_k\circ c\in\Hom(\one,Z')$ vanishes unless
$Z'=\one$, the composite $(a\otimes\id_X)\circ(\id_X\otimes c)\in\End(X)$ equals
$s=\beta\,F[X,X^*,X,X]_{(\one,0,0),(\one,0,0)}\ne0$. Replacing $c$ by $c/s$ we get
$(a\otimes\id_X)\circ(\id_X\otimes c)=\id_X$. The other composite
$u=(\id_{X^*}\otimes a)\circ(c\otimes\id_{X^*})\in\End(X^*)$ is a scalar $t$, and
$t\,a=a\circ(\id_X\otimes u)=a\circ\bigl(((a\otimes\id_X)\circ(\id_X\otimes c))\otimes\id_{X^*}\bigr)=a$
by the interchange law, so $t=1$. Thus $(X^*,a,c)$ exhibits $X^*$ as a right dual of $X$. Repeating the calculation
for $X^*$, whose partner is $X$, exhibits $X^*$ as a left dual of $X$. Duals of direct sums
are direct sums of duals.
\end{proof}

\subsection{Determining an associator from a generator}\label{sec:determine}
There are two different ways to save work with the pentagon. Suppose first that
we have \emph{two solutions}. How many entries do we need to compare?
The next lemma is the reason we can distribute a small table of F-symbols and
use it to test equivalences.
\begin{lemma}\label{lem:Hdetermines}
Let $F_1,F_2$ be two families of invertible F-matrices for the same fusion rules, both
satisfying the pentagon equation, with identity F-matrices on unit legs, such that every simple
object is a summand of a tensor power of $V$. If $F_1$ and $F_2$ agree on all blocks
$[X,Y,V,T]$, they agree everywhere.
\end{lemma}

\begin{proof}
Give a label $W$ depth $n$ if $n$ is the least exponent for which $W$ occurs in
$V^{\otimes n}$. The two tables agree for third input of depth zero or one by
the unit condition and the hypothesis. For a label $W$ of depth $n>1$ choose
a predecessor $W'$ of depth $n-1$ with $W\subset W'\otimes V$.
Use the pentagon~\eqref{eq:pentagon-matrix} with inputs $X,Y,W',V$ and output $E$.
Suppressing the spectator multiplicity indices, the five factors have blocks
\[
\begin{array}{c|ccccc}
& M_1&M_2&N_1&N_2&N_3\\\hline
 &F[P,W',V,E]&F[X,Y,R,E]&F[X,Y,W',Q]&F[X,T,V,E]&F[Y,W',V,S].
\end{array}
\]
The third input in every factor except $M_2$ is $W'$ or $V$. Those four factors
agree by induction. Solving for $M_2$ gives $M_1^{-1}N_1N_2N_3$ in both tables.
Taking the summand $R=W$ proves the induction step.
\end{proof}

What if we have only a candidate table? The preceding argument shows that
there is at most one answer. It does not show that the answers obtained from
different pentagons are compatible. For that we use $V$ in the \emph{fourth}
position.
\subsection{Reducing the pentagon equation to one generator}\label{sec:reduction}
The pentagon equations are highly redundant. The following reduction to the five-tuples whose
fourth object is a fixed generator is well known in spirit: it is the standard argument with the
associahedron from the proof of coherence~\cite{MacLane}. We include a short proof for
completeness, since we could not locate a reference in exactly this form, with multiplicities and
without a unit normalisation.

\begin{lemma}\label{lem:reduction}
Let $I$ be a finite set of labels with nonnegative integers $N_{ab}^c$ ($a,b,c\in I$) satisfying
$\sum_zN_{ab}^zN_{zc}^t=\sum_zN_{bc}^zN_{az}^t$ for all $a,b,c,t$, and let $F[a,b,c,t]$ be
invertible matrices over a field, with rows and columns indexed as in Definition~\ref{def:F}.
Fix $v\in I$ and let $I_v\subseteq I$ be the set of labels $d$ for which there is a path
$v=x_1\to x_2\to\dots\to x_n=d$, $n\ge1$, with $N_{x_jv}^{x_{j+1}}\ne0$ for all $j$ (in a fusion
category: the simple summands of $v^{\otimes n}$, $n\ge1$). If the pentagon
equation~\eqref{eq:pentagon-matrix} holds for all five-tuples $(a,b,c,v,e)$ with $a,b,c,e\in I$,
then it holds for all five-tuples $(a,b,c,d,e)$ with $d\in I_v$. In particular, if $I_v=I$, it
holds for all five-tuples.
\end{lemma}

No unit object, unit normalisation or triangle axiom is involved. If $I$ is the set of simple
objects of a fusion category in which every simple object is a summand of some $v^{\otimes n}$ and
$v$ is self-dual (so that $\one$ is a summand of $v\otimes v$), then $I_v=I$. If the unit is only a
summand of $v^{\otimes0}$, the remaining case $d=\one$ holds as soon as the F-matrices with unit
third leg are identities, since the pentagon for $(a,b,c,\one,e)$ then reads $F[a,b,c,e]=F[a,b,c,e]$.

\begin{proof}
\emph{A device for proving the matrix identity.}
We will use row vectors so that the products in the diagram above can be read in
the order written. This auxiliary convention concerns only the pentagon.
We describe the category with the specified fusion maps after the proof. Let $\mathcal M$ be the category of $I$-graded finite-dimensional vector
spaces $X=(X_a)_{a\in I}$, with graded linear maps as morphisms, and with the bifunctor
$(X\otimes Y)_c=\bigoplus_{a,b}X_a\otimes Y_b\otimes H^{ab}_c$, where $H^{ab}_c$ has basis the
multiplicity indices $0,\dots,N_{ab}^c-1$. A label $a$ is identified with the object that is the
ground field in degree $a$ and zero elsewhere. For labels $a,b,c$ the $t$-components of
$(a\otimes b)\otimes c$ and $a\otimes(b\otimes c)$ have bases indexed by the triples $(z,i,j)$ and
$(z',k,l)$ of Definition~\ref{def:F}, and we let $\alpha_{a,b,c}$ act on the $t$-component by the
matrix $F[a,b,c,t]$, on coefficient row vectors, so that composites correspond to matrix products in
the order written. For arbitrary objects put
$\alpha_{X,Y,W}=\sum_{a,b,c}\id_{X_a\otimes Y_b\otimes W_c}\otimes\alpha_{a,b,c}$. This is a
natural isomorphism $(X\otimes Y)\otimes W\to X\otimes(Y\otimes W)$: natural because it acts as the
identity on the spaces $X_a,Y_b,W_c$, and invertible because every $F[a,b,c,t]$ is; no pentagon is
needed for this. For objects $X,Y,W,U$ let $\mathrm P(X,Y,W,U)$ be the statement that the pentagon
diagram for $\alpha$ with these four objects commutes.

\emph{(1) Dictionary.} For labels $a,b,c,d$, on the $e$-component the five maps of the pentagon
diagram, $\alpha_{a\otimes b,c,d}$, $\alpha_{a,b,c\otimes d}$, $\alpha_{a,b,c}\otimes\id_d$,
$\alpha_{a,b\otimes c,d}$ and $\id_a\otimes\alpha_{b,c,d}$, have the matrices $M_1$, $M_2$, $N_1$,
$N_2$, $N_3$ of~\eqref{eq:pentagon-matrix}: the direct sums over $P,R,Q,T,S$ there are exactly the
decompositions of $a\otimes b$, $c\otimes d$, $b\otimes c$, \dots\ into labels, with the identity
on the multiplicity spaces. So $\mathrm P(a,b,c,d)$ holds if and only if~\eqref{eq:pentagon-matrix}
holds for $(a,b,c,d,e)$ for every $e$.

\emph{(2) Additivity.} For arbitrary objects, each of the five maps in $\mathrm P(X,Y,W,U)$ is,
by definition, the sum over labels $a,b,c,d$ of the identity of $X_a\otimes Y_b\otimes W_c\otimes U_d$
tensored with the corresponding map for $(a,b,c,d)$. So $\mathrm P(X,Y,W,U)$ holds if and only if
$\mathrm P(a,b,c,d)$ holds for all labels with $X_a,Y_b,W_c,U_d\ne0$. Also, if $\mathrm P(a,b,c,d)$
holds then so do its tensor products with an identity on the left or on the right, by
functoriality of $\otimes$.

\emph{(3) The associahedron.} For objects $X_1,\dots,X_5$ the bracketings of
$X_1\otimes\dots\otimes X_5$ and the single applications of $\alpha$ to a subterm form the
vertices ($14$) and edges ($21$) of the associahedron $K_5$~\cite{Stasheff,MacLane}. Its nine faces
are six pentagons, $\mathrm P(X_1,X_2,X_3,X_4)\otimes\id_{X_5}$, $\id_{X_1}\otimes\mathrm P(X_2,X_3,X_4,X_5)$,
$\mathrm P(X_1\otimes X_2,X_3,X_4,X_5)$, $\mathrm P(X_1,X_2\otimes X_3,X_4,X_5)$,
$\mathrm P(X_1,X_2,X_3\otimes X_4,X_5)$ and $\mathrm P(X_1,X_2,X_3,X_4\otimes X_5)$, and three
squares. Two squares commute by naturality of $\alpha$ with respect to the morphism $\alpha$ in one of
its arguments, and the third, in which two associators act on disjoint parts of the bracketing,
commutes by functoriality of $\otimes$. The boundary of $K_5$ is a $2$-sphere, so the complement of
one open face is a disc subdivided by the other eight faces, whose boundary is the boundary of the
missing face; so, since all edges are isomorphisms, the composite around the missing face is a
product of conjugates (by composites along edge paths) of the composites around the other eight
faces. Hence if eight of the nine faces commute, so does the ninth.

\emph{(4) Induction.} For $d\in I_v$ let $n(d)$ be the least $n$ for which a path as in the
statement exists. We prove $\mathrm P(a,b,c,d)$ for all labels $a,b,c$ by induction on $n(d)$. If
$n(d)=1$ then $d=v$, and this is the hypothesis together with (1). If $n(d')=n+1$, then
$N_{dv}^{d'}\ne0$ for some $d$ with $n(d)=n$, so $d'$ occurs in $d\otimes v$. Apply (3) to
$(a,b,c,d,v)$. The face $\mathrm P(a,b,c,d)\otimes\id_v$ commutes by induction; the faces
$\id_a\otimes\mathrm P(b,c,d,v)$, $\mathrm P(a\otimes b,c,d,v)$, $\mathrm P(a,b\otimes c,d,v)$ and
$\mathrm P(a,b,c\otimes d,v)$ have fourth object $v$ and commute by the hypothesis and (2); the
three squares commute. Hence $\mathrm P(a,b,c,d\otimes v)$ holds, and by (2) so does
$\mathrm P(a,b,c,d')$. By (1) this is the claim.
\end{proof}

\subsection{From matrices to a category}\label{sec:rebuild}
\begin{proposition}\label{prop:reconstruct}
Suppose the multiplicities form a unital associative based ring and we have
invertible F- and R-blocks satisfying the pentagon, both hexagons and the
unit identities above. Then they are the matrices of a split semisimple
braided monoidal category with the given multiplicities. Under the hypotheses
of Proposition~\ref{prop:rigid} it is a fusion category.
\end{proposition}

\begin{proof}
Take the graded vector spaces of Lemma~\ref{lem:reduction} and tensor
product as in the proof, with the multiplicity basis vectors now dual to the
fusion maps. A fusion map is a coordinate functional. We want the pullback of
the right basis of functionals along the associator to be the right basis
in~\eqref{eq:F}. If the associator acts on column vectors of summand coordinates
by $A$, that equation reads $I=FA$. Thus we use $A=F^{-1}$. Along the top
path of the pentagon the column matrix is $M_2^{-1}M_1^{-1}$, just the inverse
of the row product in~\eqref{eq:pentagon-matrix}. The lower path works in the
same way. The unit identities give the triangle with the usual unitors.

By~\eqref{eq:R} the matrix on summand columns for the crossing is $R[X,Y,Z]$.
Extending the maps by direct sums gives natural isomorphisms whenever the
blocks are invertible. Evaluating the two hexagons against every fusion map
gives precisely~\eqref{eq:H1} and~\eqref{eq:H2}. These coordinate tests suffice
because the maps to simple summands separate morphisms. Finally
Proposition~\ref{prop:rigid} supplies duals when its hypotheses hold.
\end{proof}

For the fusion rules of $\CF$ we apply Lemma~\ref{lem:reduction} with $v=V$: $V$ is self-dual and every simple
object is a summand of $V^{\otimes n}$, $n\le4$, so $I_V$ is everything, and the pentagon equation
for all $1{,}030{,}051$ five-tuples reduces to the $63{,}841$ five-tuples $(A,B,C,V,E)$.

\section{Certifying the table}\label{sec:verification}
In Section~\ref{sec:four} a single prime sufficed to disprove an equality.
To prove an equality the task is different. After clearing denominators we
bound the coefficients of the \emph{difference} of the two expressions.
If enough primes divide each coefficient, the difference must vanish.
The bound depends only on the proposed entries. It tells us nothing about
how accurately they reproduce the computation that suggested them.

\subsection{What we will prove about the table}
We use the following fields, with $\zeta_{13}=\zeta^4$ and a superscript $+$ denoting
the maximal real subfield.
\[
\K=\Q(\zeta)\supset\Lf=\Q(\zeta+\zeta^{-1}),\qquad
\Kt=\Q(\zeta^4)\supset\kk=\Kt^+,
\]
Their degrees, in order, are $24,12,12,6$. We propose a table of F-symbols over
$\kk$ and R-symbols over $\Kt$. By a gauge we mean a choice of basis changes as
in Section~\ref{sec:conventions}.
\begin{theorem}\label{thm:main}
For the fusion rules of $\CF$, the data $(F,R)$ have the following properties.
\begin{enumerate}[label=(\roman*)]
\item Both hexagon equations~\eqref{eq:H1},~\eqref{eq:H2} hold exactly, for all four-tuples of
simple objects and all multiplicity indices.
\item The pentagon equation~\eqref{eq:pentagon} holds exactly for all five-tuples of simple objects
and all multiplicity indices.
\item Every F-matrix and every R-matrix is invertible, every F-matrix with the unit object among
its first three legs is the identity under the natural identification of its labels, and every
object $X$ is self-dual with $F[X,X,X,X]_{(\one,0,0),(\one,0,0)}=1/d_X$, $d_X$ the quantum
dimension~\eqref{eq:qdim}.
\item The numbers
\[
\tilde\theta_X=d_X^{-1}\sum_Zd_Z\Tr R[X,X,Z],\qquad
\tilde S_{XY}=\sum_Zd_Z\Tr\bigl(R[Y,X,Z]\,R[X,Y,Z]\bigr)
\]
are exactly the twists $q^{(X,X+2\rho)}$ and the ratios $S_{XY}/S_{\one\one}$ of the Kac--Peterson
$S$-matrix, and $R[Y,X,Z]\,R[X,Y,Z]=\tilde\theta_Z\tilde\theta_X^{-1}\tilde\theta_Y^{-1}\cdot\id$ for
all $X,Y,Z$. The matrix $\tilde S$ is invertible: $\tilde S^2=\mathcal D^2\cdot\id$ with
$\mathcal D^2=\sum_Xd_X^2$.
\item With the labels of the simple objects fixed, no gauge has all F-symbols in a proper subfield
of $\kk$, and no gauge has all F- and R-symbols in a proper subfield of $\Kt$.
\end{enumerate}

Consequently the data define a braided fusion category over $\Kt$, with F-symbols over $\kk$ and
the fusion rules of $\CF$ (rigid by (iii) and Proposition~\ref{prop:rigid}), and after extension to $\C$ at $q=e^{2\pi i/52}$ with its spherical
structure of positive dimensions it is a modular tensor category with dimensions $d_X$, twists
$q^{(X,X+2\rho)}$ and the Kac--Peterson $S$-matrix (Proposition~\ref{prop:modular}).
\end{theorem}

We denote the resulting category after extension to $\C$ by $\Tab$.
We prove (iii), (ii), (i) and (iv) in that order, then return to the eight
entries of Section~\ref{sec:four} to prove (v). The data and verification
programs are described in Appendices~\ref{sec:data} and~\ref{sec:availability}.

All checks in this section are run on the data files themselves: the F-table over $\kk$ (stored in
the real basis of $\Lf$, so that the same verifiers read it) and the R-symbols over $\Kt$.

\subsection{Height bounds}
We work in $\K=\Q(\zeta)$. For $p\equiv1\bmod52$ there are $24$ choices
of a primitive 52nd root in $\F_p$. Sending $\zeta$ to any such root
defines a homomorphism on $\Z[\zeta]$. Denominators must be cleared or
checked to be units before reduction.
Write $\Z[\zeta]=\Z[x]/(\Phi_{52})$, with
$\Phi_{52}(x)=\Phi_{13}(-x^2)=\sum_{k=0}^{12}(-1)^kx^{2k}$, and for $u\in\Z[\zeta]$ let
$\norm u$ be the largest absolute value of a coefficient of its representative of degree less
than $24$. For $0\le k\le46$ write $\zeta^k=\sum_{j<24}r_{kj}\zeta^j$ and put
$c=\max_j\sum_{k=0}^{46}(\min(k,46-k)+1)\,|r_{kj}|$; a direct computation gives $c=46$. Then
$\norm{uv}\le c\norm u\norm v$: the product of the representatives has degree at most
$46$, its coefficient of $x^k$ is a sum of at most $\min(k,46-k)+1$ products, and reducing $x^k$ to
$\sum_jr_{kj}x^j$ gives the bound. An element
$a_0+\sum_{k=1}^{11}a_kc_k$ with integer $a_k$ has $\norm\cdot\le2\max|a_k|$ in the power basis.

\begin{lemma}\label{lem:height}
Let $u\in\Z[\zeta]$ and let $\mathcal P$ be a set of primes $p\equiv1\pmod{52}$ such that the
image of $u$ under $\zeta\mapsto z$ vanishes for each of the $24$ roots $z$ of $\Phi_{52}$ in
$\F_p$, for every $p\in\mathcal P$. If $\norm u<\prod_{p\in\mathcal P}p$ then $u=0$. If $u$
is real (fixed by $\zeta\mapsto\zeta^{-1}$), it suffices that the images vanish at $12$ roots, one
from each pair $\{z,z^{-1}\}$.
\end{lemma}

\begin{proof}
The reduction of the representative of $u$ modulo $p$ has degree less than $24$ and $24$
distinct roots, so all its coefficients are divisible by $p$, hence by $\prod p$, hence zero. If
$u$ is real, its image at $z^{-1}$ is the image of $\bar u=u$ at $z$.
\end{proof}

\begin{lemma}\label{lem:matrix-bound}
Let $A_1,\dots,A_r$ and $B_1,\dots,B_t$ be matrices over $\K$ such that the products
$A=A_1\cdots A_r$ and $B=B_1\cdots B_t$ are defined and of the same shape, with inner dimensions
at most $n$. Let $s_M$ be positive integers with $s_MM$ integral over $\Z[\zeta]$ and
$\norm{s_MM_{ij}}\le H_M$ for all entries. If for every $p$ in a set $\mathcal P$ of primes, none
dividing any $s_M$, the reductions satisfy $A=B$ at all $24$ roots, and
\[
\prod_{p\in\mathcal P}p>n^{r-1}c^{r-1}\prod_iH_{A_i}\prod_js_{B_j}+n^{t-1}c^{t-1}\prod_jH_{B_j}\prod_is_{A_i},
\]
then $A=B$ over $\K$.
\end{lemma}

\begin{proof}
Multiply $A-B$ by $\prod s_{A_i}\prod s_{B_j}$; each entry becomes an element of $\Z[\zeta]$
whose norm is bounded by the right hand side, since an entry of a product of $r$ matrices is a sum of
at most $n^{r-1}$ products of $r$ entries. Apply Lemma~\ref{lem:height}.
\end{proof}

In the programs, $s_M$ is the least common multiple of the common denominators of the blocks
assembled into $M$ (in the pentagon, for the scalar equation in a given row and column, only the
blocks of $M_1,M_2,N_1,N_3$ that meet that row or column), $H_M$ is computed from the stored
numerators with the factor $2$ for the change of basis, and the primes are the primes
$p\equiv1\pmod{52}$ below $2^{31}$, in decreasing order, that divide no denominator; each identity
is checked modulo the first $k$ of them, with $k$ least such that the product exceeds twice the
bound. The checks are done with full matrices, independently for each four-tuple or five-tuple.
The pentagon and hexagon checks take the exported matrices as input.
They do not require the quantum group calculation.

\subsection{Invertibility, units and the dimensions}\label{sec:invert}
All $58{,}740$ F-matrices are invertible modulo $p=1073741189$, hence over $\K$ (the determinant of
the scaled matrix is an element of $\Z[\zeta]$ with nonzero image). The R-matrices are invertible
because \file{exact\_checks.py} multiplies each by its proposed inverse and obtains the identity. The following are checked exactly on the data (\file{exact\_checks.py}): the
$6{,}859$ F-matrices with a unit among their first three legs are identities in the sense of
Section~\ref{sec:conventions}; $N_{XX}^\one=1$ for all $X$; and
$F[X,X,X,X]_{(\one,0,0),(\one,0,0)}\cdot d_X=1$ in $\K$ for all $16$ objects, with $d_X$ given
by~\eqref{eq:qdim}. This proves Theorem~\ref{thm:main}(iii).

\subsection{The pentagon equation}\label{sec:pentagon}
The pentagon equation~\eqref{eq:pentagon-matrix} for all five-tuples amounts to about
$4\times10^{11}$ scalar equations, with matrices up to $19{,}900\times19{,}900$. It follows from the
pentagons with fourth object $V$ and Lemma~\ref{lem:reduction}.

\emph{Fourth object $V$} (\file{pent\_reduced.py}). For all $63{,}841$ five-tuples $(A,B,C,V,E)$ (the
largest of dimension $n_{ABCVE}=3380$; $\sum n^3\approx1.8\times10^{12}$), the
identity~\eqref{eq:pentagon-matrix} is checked as full matrices at the $12$ representatives of the inverse pairs of roots
(Lemma~\ref{lem:height}; the F-symbols are real) of the first $k$ primes $p\equiv1\pmod{52}$ below
$2^{31}$, with $k$ the least number for which the product exceeds twice the bound of
Lemma~\ref{lem:matrix-bound} for that five-tuple. The bounds reach $1176$ bits; between $1$ and $38$
primes are needed (mean $9.1$). There were no failures, so the pentagon equation holds exactly for all five-tuples with fourth object
$V$. The run took $39{,}892$ seconds with $2$ workers
(\file{fields/\allowbreak logs/\allowbreak pent\_reduced\_descended.log}).

\emph{By Lemma~\ref{lem:reduction}.} Since every simple object of $\CF$ is a summand of a positive
tensor power of $V$, and the F-matrices are invertible, the pentagon equation for the five-tuples with
fourth object $V$ implies it for all $1{,}030{,}051$ five-tuples. This proves Theorem~\ref{thm:main}(ii).

\emph{Larger exact subsets} (\file{pent\_exact\_subset.py}). Independently of the reduction, the
pentagon equation is proved, by the same method and at all $24$ roots, for all $339{,}330$
five-tuples (from all $16$ objects) with $n_{ABCDE}\le50$ (bounds up to $810$ bits, up to $27$ primes,
$38{,}984{,}496$ five-tuple checks, $21{,}721$ seconds with $2$ workers), for all $13{,}137$ five-tuples
of objects from $\{\ob{0000},\ob{0001},\ob{0002},\ob{0010},\ob{1000},\ob{0004},\ob{2000}\}$ (dimensions
up to $395$, bounds up to $391$ bits) and for all $1{,}585$ five-tuples from
$\{\ob{0000},\ob{0001},\ob{1000},\ob{0004},\ob{2000}\}$. No failures. These tests include pentagons with no input equal to $V$.

\subsection{Hexagons}
\file{verify\_hex\_bin.py} checks both identities~\eqref{eq:hex-matrix} for all $58{,}740$
four-tuples at all $24$ roots, and $RR^{-1}=1$ for all R-blocks. The bounds (twice the bound of
Lemma~\ref{lem:matrix-bound}) reach $1293$ bits, and the number of primes needed per four-tuple
ranges from $1$ to $42$. There were no failures. Since every F-matrix is invertible, this
proves Theorem~\ref{thm:main}(i). The computation took $8593$ seconds with $2$ workers. We also
checked $RR^{-1}=1$ directly in exact rational arithmetic (\file{exact\_checks.py}).

\subsection{The category of the table}
We now have the pentagon, the unit conditions and both hexagons. Proposition~\ref{prop:reconstruct} gives a braided monoidal category
over $\Kt$. The unit channel in each $F[X,X,X,X]$ has coefficient $1/d_X$
by Section~\ref{sec:invert}, so Proposition~\ref{prop:rigid} with $X^*=X$
makes it rigid. In particular the category whose complex realization
we denoted by $\Tab$ exists. It remains to compute its categorical dimensions.

\subsection{Modular data}\label{sec:modular}
From the exact R-symbols and the quantum dimensions~\eqref{eq:qdim}, we computed in $\K$, with
rational arithmetic (\file{exact\_checks.py}),
\[
\tilde\theta_X=\frac1{d_X}\sum_Zd_Z\Tr R[X,X,Z],\qquad
\tilde S_{XY}=\sum_Zd_Z\Tr\bigl(R[Y,X,Z]R[X,Y,Z]\bigr),
\]
which in a ribbon category with dimensions $d_X$ are the twists and the unnormalised $S$-matrix.
We found $\tilde\theta_X=q^{(X,X+2\rho)}$ for all $X$, and $\tilde S_{XY}=S_{XY}/S_{\one\one}$ for
all $256$ pairs, where
\[
\frac{S_{XY}}{S_{\one\one}}=\frac{\sum_{w\in W}\varepsilon(w)\,q^{-2(w(X+\rho),Y+\rho)}}
{\sum_{w\in W}\varepsilon(w)\,q^{-2(w\rho,\rho)}}
\]
is the Kac--Peterson formula~\cite{KacPeterson}, $W$ the Weyl group of $F_4$ (of order $1152$).
We also found $R[Y,X,Z]R[X,Y,Z]=\theta_Z\theta_X^{-1}\theta_Y^{-1}\cdot\id$ for all $2{,}302$
triples (the balancing identity). This proves Theorem~\ref{thm:main}(iv).
Finally, $\tilde S\tilde S=\mathcal D^2\cdot\id$ holds exactly, with $\mathcal D^2=\sum_Xd_X^2\ne0$
(\file{s\_nondegenerate.py}; all objects are self-dual, so the charge conjugation matrix is the
identity); in particular $\tilde S$ is invertible.

\subsection{Modularity}\label{sec:modularity}
We use the data over $\C$ through the embedding $\zeta\mapsto e^{2\pi i/52}$. For a fusion category
over $\C$, the squared norm $|X|^2$ of a simple object and the global dimension
$\dim\cC=\sum_X|X|^2$ are defined in~\cite{ENO}; $\cC$ is pseudo-unitary if $\dim\cC$ equals its
Frobenius--Perron dimension.

\begin{lemma}\label{lem:norm}
Let $X$ be a self-dual simple object with $N_{XX}^\one=1$, in data with identity F-matrices on unit
legs, and put $f=F[X,X,X,X]_{(\one,0,0),(\one,0,0)}$. Then
$(F[X,X,X,X]^{-1})_{(\one,0,0),(\one,0,0)}=f$ and $|X|^2=f^{-2}$.
\end{lemma}

\begin{proof}
Let $a=\phi^{XX\to\one}_0$ and $c$ the vector of $\Hom(\one,X\otimes X)$ with $a\circ c=1$. As in the
proof of Proposition~\ref{prop:rigid}, $(a\otimes\id_X)\circ(\id_X\otimes c)=f\cdot\id_X$; expanding
$\phi^{X\one\to X}_0\circ(\id_X\otimes a)$ in the left-bracketed basis with the inverse F-matrix and
composing with $c\otimes\id_X$ gives $(\id_X\otimes a)\circ(c\otimes\id_X)=f'\cdot\id_X$ with
$f'=(F[X,X,X,X]^{-1})_{(\one,0,0),(\one,0,0)}$. With $c'=c/f$ the first composite is $\id_X$, and the
proof of Proposition~\ref{prop:rigid} shows that the second is then $\id_X$ as well, so $f'=f$. Thus
$(X,a,c')$ exhibits $X$ as its own dual on both sides. With the identity as isomorphism
$X\to X^{**}$, the two traces in the definition of $|X|^2$ in~\cite{ENO} are both $a\circ c'=1/f$, so
$|X|^2=f^{-2}$.
\end{proof}

\begin{proposition}\label{prop:modular}
The braided fusion category defined by the data, with its spherical structure of positive dimensions,
is a modular tensor category with dimensions $d_X$, twists $\theta_X=q^{(X,X+2\rho)}$ and $S$-matrix that
of Kac and Peterson.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:main}(iii) and Lemma~\ref{lem:norm}, $|X|^2=d_X^2$ for every simple $X$, so
$\dim\cC=\sum_Xd_X^2$. The numbers $d_X$ are positive at our embedding, and
$\sum_ZN_{XY}^Zd_Z=d_Xd_Y$ exactly (\file{pseudo\_unitary.py}). So $(d_Z)$ is a positive eigenvector of
the fusion matrix of $V$, which is irreducible because every simple object is a summand of a power of
$V$; by the Perron--Frobenius theorem $d_X$ is the Frobenius--Perron dimension of $X$ for every $X$, and
$\cC$ is pseudo-unitary. By~\cite[Proposition~8.23]{ENO} it has a unique spherical structure with positive
dimensions, and these are the $d_X$. A spherical braided fusion category is ribbon, with twist $\theta$
determined by the braiding and the spherical structure~\cite{BakalovKirillov}; its trace satisfies
$\Tr(\theta_X)=\Tr(c_{X,X})$ and $\Tr(c_{Y,X}c_{X,Y})=\tilde S_{XY}$ for the unnormalised $S$-matrix. For an
endomorphism $u$ of $X\otimes Y$ with matrix $M_Z$ on each $\Hom(X\otimes Y,Z)$ in the basis of fusion
maps, $\Tr(u)=\sum_Zd_Z\Tr M_Z$, and by~\eqref{eq:R} the matrices of $c_{X,X}$ and of $c_{Y,X}c_{X,Y}$ on
$\Hom(X\otimes X,Z)$ and $\Hom(X\otimes Y,Z)$ are $R[X,X,Z]$ and $R[Y,X,Z]R[X,Y,Z]$. So
$\theta_X=\tilde\theta_X$ and the $S$-matrix is $\tilde S$, which equal $q^{(X,X+2\rho)}$ and the
Kac--Peterson values, and $\tilde S^2=\mathcal D^2\cdot\id$, exactly (Section~\ref{sec:modular}). So
$\tilde S$ is invertible and the category is modular.
\end{proof}

As a check of Lemma~\ref{lem:norm} on the data, the identity
\[(F[X,X,X,X]^{-1})_{(\one,0,0),(\one,0,0)}=F[X,X,X,X]_{(\one,0,0),(\one,0,0)}\]
holds for all $16$ objects modulo two primes at all $12$ representatives of the inverse pairs of roots (\file{pseudo\_unitary.py},
\file{logs/pseudo\_unitary.log}).

\subsection{The smallest fields with fixed labels}\label{sec:fields}\label{sec:normalform}
The F- and R-symbols are given over $\kk$ and $\Kt$ respectively. Could a
different choice of bases put the entries in smaller fields?

\emph{The associator.} The quotient $r(V)$ of~\eqref{eq:corner} belongs to
every field containing the F-symbols in any gauge with the given labels.
In fact it generates $\kk$. To see this, substitute $q=2^a$ modulo $53$ in
the lower right entry of~\eqref{eq:cornerV}, which equals $r(V)$.
\[
\begin{array}{c|rrrrrr}
 a&1&3&5&7&9&11\\ \hline
 \sigma_a(r(V))\bmod(q-2,53)&9&17&17&19&13&39
\end{array}
\]
There are at least five distinct conjugates, even though two residues coincide.
The degree divides $[\kk:\Q]=6$, hence is six.
The short calculation can be checked against the binary table with
\file{four\_entries.py}.

\emph{The braiding.} On the unit channel of $V\otimes V$ the crossing has
eigenvalue $q^{-24}$. The source and target are identical and the channel has
multiplicity one, so the eigenvalue is independent of the basis. Its order is
$13$. Thus the field of any labelled F- and R-table contains $\Kt$.
This proves Theorem~\ref{thm:main}(v).

\emph{Comparison.} Galindo~\cite[Theorem~3.7]{Galindo} proves that the fusion
category underlying $\cC(\mathfrak g,k)$ has a split form over $\Q(\zeta+\zeta^{-1})$ with
$\zeta=e^{\pi i/(r^\vee(k+h^\vee))}$, $r^\vee$ the lacing number; for $\CF$ this is $\Lf=\Q(\zeta_{52})^+$,
of degree $12$. For comparison, the fusion category underlying $\Tab$ has a split form over the subfield
$\kk$ of index $2$, and by the argument above no smaller field is possible with the labels fixed. For
the braided category, Galindo shows that no split real form exists for the standard braiding except
for $\cC(E_8,1)$ and $\cC(D_{4m},1)$; this agrees with $\Kt$, which is not real, being the smallest
field for the braided data.

\emph{$q$ and $-q$.} Since $\sigma_{27}$ ($q\mapsto-q$) fixes $\kk$ and $\Kt$, replacing $q$ by $-q$ in our table leaves every F- and R-entry unchanged.

\section{Autoequivalences and braidings}\label{sec:autoeq}

\subsection{What was known}
Gannon determined the automorphisms of the fusion rings of all affine Lie algebras~\cite{Gannon}.
For $F_4$ at level $4$ he found an automorphism of order $4$, which he calls $\pi_4$, and showed that
$\pi_4,\pi_4^2,\pi_4^3$ are the only nontrivial ones~\cite[Section~3.8 and Theorem~3.F4]{Gannon}; in
our labels
\[
\pi_4=(\ob{0001}\ \ob{1000}\ \ob{2000}\ \ob{0004})(\ob{0010}\ \ob{0100}\ \ob{0020}\ \ob{0003})
(\ob{1001}\ \ob{1002}\ \ob{1010}\ \ob{0012}),
\]
fixing $\ob{0000},\ob{0002},\ob{0011},\ob{0101}$.
We now ask which powers of $\pi=\pi_4$ lift in $\Tab$. For each lift we must
decide what happens to the braiding, and whether two lifts inducing the same
permutation can differ as tensor functors.
\subsection{Lifting a permutation}
A tensor equivalence takes simples to simples. Once we choose isomorphisms
from their images to the chosen representatives, its tensor structure gives
a change of basis on each trivalent space. Conversely such changes of basis
specify the tensor structure on simple pairs and hence on direct sums.
The compatibility with the associator is exactly the gauge equation below.
We can normalize the unit isomorphism by choosing the identification at the unit.

For a fusion ring automorphism $\pi$ we write
\[(\pi\cdot F)[X,Y,W,T]=F[\pi^{-1}X,\pi^{-1}Y,\pi^{-1}W,\pi^{-1}T]\]
and similarly $\pi\cdot R$, with multiplicity indices unchanged; $\sigma_a\cdot(F,R)$ is the data at
$q\mapsto q^a$; and $R^{\mathrm{rev}}[X,Y,Z]=R[Y,X,Z]^{-1}$ is the reverse braiding
$c^{\mathrm{rev}}_{X,Y}=c_{Y,X}^{-1}$. A monoidal equivalence from the category defined by $F$
to the one defined by $F'$ inducing $\pi$ exists exactly when there is
a unit-preserving gauge $h$ with $h\cdot(\pi\cdot F)=F'$.
For fixed $\pi$, a natural isomorphism between two such functors is given
by a scalar on each simple object. It is monoidal precisely when the two
gauges differ by the change of basis induced by these scalars.

\subsection{Braidings}
\begin{proposition}\label{prop:twobraidings}
Let $(\cC,c)$ be a braided fusion category over $\C$ with at least one non-unit simple object, whose M\"uger centre is trivial, and suppose that
$X\otimes Y$ is not simple for any simple $X,Y\ne\one$. Then the underlying fusion category has exactly
two braidings, $c$ and $c^{\mathrm{rev}}$.
\end{proposition}

\begin{proof}
A braiding $c'$ on $\cC$ defines a fully faithful braided tensor functor $s':\cC\to\mathcal Z(\cC)$,
$X\mapsto(X,c'_{-,X})$, with $s'$ followed by the forgetful functor equal to the identity. Since the
M\"uger centre of $(\cC,c)$ is trivial, the functor $\cC\boxtimes\cC^{\mathrm{rev}}\to\mathcal Z(\cC)$,
$X\boxtimes Y\mapsto(X\otimes Y,\ c_{-,X}\text{ and }c^{\mathrm{rev}}_{-,Y})$, is an equivalence
\cite[Proposition~3.7]{DGNO}. So the simple objects of $\mathcal Z(\cC)$ are the $X\boxtimes Y$, with
underlying object $X\otimes Y$. For simple $Z$ the object $s'(Z)$ is simple, since $s'$ is fully
faithful; so $s'(Z)=X\boxtimes Y$ with $X\otimes Y\cong Z$, hence $s'(Z)\in\{Z\boxtimes\one,
\one\boxtimes Z\}$. If $s'(Z)=Z\boxtimes\one$ and $s'(W)=\one\boxtimes W$ with $Z,W\ne\one$, then
$s'(Z\otimes W)\cong Z\boxtimes W$ is simple, while $Z\otimes W$ has at least two simple summands,
each with nonzero image: a contradiction. So either $s'(Z)\cong Z\boxtimes\one=(Z,c_{-,Z})$ for all
simple $Z$, or $s'(Z)\cong\one\boxtimes Z=(Z,c^{\mathrm{rev}}_{-,Z})$ for all simple $Z$. An isomorphism
$(Z,c'_{-,Z})\cong(Z,c_{-,Z})$ in $\mathcal Z(\cC)$ is a scalar multiple of $\id_Z$ commuting with the
half braidings, so $c'_{-,Z}=c_{-,Z}$; by naturality $c'=c$ in the first case, and $c'=c^{\mathrm{rev}}$
in the second. Finally $c\ne c^{\mathrm{rev}}$, since otherwise every object would be in the M\"uger
centre.
\end{proof}

For $\Tab$ and all its Galois conjugates there are sixteen simples and the hypotheses hold. No tensor product
of two non-unit simple objects is simple, and for every simple $X\ne\one$ some monodromy
$R[Y,X,Z]R[X,Y,Z]$ is a scalar different from $1$ (Section~\ref{sec:modular};
\file{autoeq\_checks.py}). Consequently, if $\Phi$ is a monoidal equivalence from $\Tab$ to a Galois
conjugate $\sigma_a\cdot\Tab$, acting on objects by $\pi$, then $\Phi$ transports $\sigma_a(c)$ to $c$ or
to $c^{\mathrm{rev}}$. The two cases are distinguished by the gauge invariant numbers $R[X,X,Z]$ on the
$100$ one-dimensional spaces, which a braided equivalence preserves.

\subsection{Results}
We allow equivalences to permute the simple objects. By the \emph{field of
moduli} we mean the fixed field in $\K$ of those $\sigma_a$ for which
the conjugate category is equivalent over $\C$ to the original one.
We ask this question both with and without the braiding.

\begin{theorem}\label{thm:autoeq}
Let $\pi=\pi_4$, and let $H=\{1,5,21,25,27,31,47,51\}\subset(\Z/52)^\times$.
\begin{enumerate}[label=(\roman*)]
\item The fusion ring of $\Tab$ has exactly four automorphisms, the powers of $\pi$.
\item $\pi^2$ lifts to a monoidal autoequivalence $\Phi$ of $\Tab$, and $\Phi$ transports $c$ to
$c^{\mathrm{rev}}$: it is a braided equivalence $\Tab\to\Tab^{\mathrm{rev}}$. The automorphisms $\pi$ and
$\pi^3$ do not lift to monoidal autoequivalences.
\item Every monoidal autoequivalence of $\Tab$ that fixes all simple objects is monoidally isomorphic to
the identity.
\item Hence the group of monoidal autoequivalences of $\Tab$ up to monoidal isomorphism is $\Z/2$,
generated by $\Phi$, and the group of braided autoequivalences is trivial. The underlying fusion
category has exactly two braidings, $c$ and $c^{\mathrm{rev}}$, and they are exchanged by $\Phi$.
\item $\pi$ lifts to a braided equivalence $\Tab\to\sigma_5\cdot\Tab$, from the category at $q$ to the
category at $q^5$. The data $\sigma_a\cdot(F,R)$ are braided equivalent to $(F,R)$ exactly for $a\in H$,
and for $a\notin H$ the fusion category $\sigma_a\cdot\Tab$ is not monoidally equivalent to $\Tab$ by any
equivalence. So the $24$ Galois conjugates of $\Tab$ form $3$ braided equivalence classes, and the field
of moduli up to relabelling of the objects, for the fusion category and for the braided category, is
the fixed field of $H$, the cubic subfield of $\Q(\zeta_{13})$ (for forms over it see
Section~\ref{sec:forms}).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Recomputed from the fusion rules by a search over permutations preserving the multiplicities
(\file{autoeq\_checks.py}, \file{fusion\_auts.py}); it agrees with~\cite[Theorem~3.F4]{Gannon}.

\emph{Which permutations are possible?}
We have already excluded $\pi$ and $\pi^3$ at fixed $q$ in Section~\ref{sec:four}.
The same calculation limits the possible changes of parameter. If
$\pi^j\cdot F\sim\sigma_a\cdot F$ (where $\sim$ means gauge equivalence), then
\[
                   r(\pi^{-j}V)=\sigma_a(r(V)).
\]
Since $r(V)$ generates $\kk$, for each $j$ this allows at most one restriction
$\sigma_a|_\kk$. We will exhibit all four possibilities, two for each of
$\id_\kk$ and $\sigma_5|_\kk$. This also excludes every $a$ outside $H$.
An independent calculation using the invariants $F_{ij}(F^{-1})_{ji}$ on
the multiplicity-free blocks $[V,V,V,V]$ and $[V,V,V,\ob{0002}]$ gives the
same restrictions (\file{nf\_witness.py}).

\emph{Constructing the lifts.}
On the one hand we can relabel a table and then normalize it. On the other
we can conjugate its coefficients. Here normalizing means choosing trivalent bases by the pivot procedure of
Section~\ref{sec:nfrule}. We need only its output as a guess for the gauge.
When the two answers agree, undoing the
first change of basis supplies a candidate gauge. For the pairs
$(j,a)=(2,1),(3,5)$ the program \file{f4\_relabel\_exact.py} reconstructs
gauges $h$ over $\Lf$ and proves
\begin{equation}\label{eq:lift}
                  h\cdot(\sigma_a\cdot F)=\pi^j\cdot F.
\end{equation}
Here is what the program has to check. On each of the $3{,}451$ blocks with
third input $V$, put $S=(\sigma_a\cdot F)[X,Y,V,T]$ and
$D=(\pi^j\cdot F)[X,Y,V,T]$. Write $L_h,R_h$ for the two block diagonal
basis changes in the gauge formula. We check $L_h S=D R_h$.
Each entry of the difference is a sum on each side of at most $n$ products
of two gauge coefficients and one table coefficient, where $n$ is the block size.
If $d_h,d_S,d_D$ clear the respective denominators and $H_h,H_S,H_D$ bound
the resulting coefficient norms, the difference after multiplication by
$d_h^2d_Sd_D$ has norm at most
\[
              n\,46^2H_h^2(H_Sd_D+H_Dd_S).
\]
We use Lemma~\ref{lem:height} at one root per inverse pair modulo each
prime, and check invertibility of every gauge matrix at a good reduction.
See \file{nf\_relabel\_exact.log}. Both sides of~\eqref{eq:lift} satisfy the
pentagon and the unit identities. Lemma~\ref{lem:Hdetermines} now gives the
identity on the whole table.

Thus $\pi^2\cdot F\sim F$ and $\pi^3\cdot F\sim\sigma_5\cdot F$.
Applying $\pi$ to the second equivalence and then applying $\sigma_5$ gives
$\sigma_5\cdot F\sim\pi\cdot F$, since $\sigma_{25}$ fixes $\kk$.
Together with the identity permutation these are the four promised cases.

\emph{Which way does the crossing go?}
Proposition~\ref{prop:twobraidings} leaves only two possibilities, so
one scalar will do. Read the crossing on the unit channel in the R-table.
\begin{equation}\label{eq:unitcross}
\begin{array}{c|ccc}
 X&V&\pi V&\pi^2 V\\\hline
 R[X,X,\one]&q^{-24}&q^{16}&q^{24}
\end{array}
\end{equation}
The gauge cancels on this channel. The lift $\Phi$ of $\pi^2$ at fixed
parameter reverses the braiding since $q^{24}$ is the inverse of $q^{-24}$
and the two differ. For the lift of $\pi$ with target $\sigma_5\Tab$ the
target scalar is $q^{5\cdot16}=q^{-24}$, so this lift preserves the braiding.
The program \file{autoeq\_checks.py} also compares all $100$ scalar channels.

\emph{Can a lift be changed without moving the objects?}
Suppose $g\cdot F=F$. We prove (iii) directly. A choice of scalars
$u_X\ne0$, $u_\one=1$, gives the gauge
\begin{equation}\label{eq:coboundary}
          g^{XY}_Z=(u_Xu_Y/u_Z)\id .
\end{equation}
It comes from a natural isomorphism of the underlying identity functor.
We can divide by any such gauge without changing the monoidal isomorphism
class of our lift.

First consider the $89$ one-dimensional spaces $\Hom(A\otimes V,C)$ with
$A\ne\one$. Choose $u_V$ to make $g^{VV}_V=1$. Starting at $V$, reach each
of the other fourteen non-unit vertices once by a single edge from a vertex
already reached. At each step choose $u_C$ to make $g^{AV}_C=1$. This leaves
$74$ unknown edge scalars.

For each nonzero entry of $F[A,V,V,C]$ involving only one-dimensional
spaces and right intermediate label $\one$ or $V$, the multiplier
in~\eqref{eq:gauge-scalar} must be $1$. These are monomial equations.
The program \file{edge\_stabilizer.py} selects entries nonzero modulo
$1073741189$ and performs integer elimination on their exponent vectors.
It finds $74$ pivots equal to $\pm1$. Thus successive substitution forces
every remaining scalar to equal $1$, over any extension of $\kk$.
An equation $x^2=1$ alone would leave a sign undetermined, which is why a rank
calculation alone would not suffice.

Next take $A=\ob{0011}$ or $\ob{0012}$. The only unknown edge gauges are
$g^{AV}_A$ on these two double loops. For a single edge from $A$ to $C$,
the column vector
\[
           \left(F[A,V,V,C]_{(A,i,0),(V,0,0)}\right)_{i=0,1}
\]
is fixed by $g^{AV}_A$, since the other three gauge factors are identities.
For $\ob{0011}$ use $C=\ob{0002},\ob{0003}$, and for $\ob{0012}$ use
$C=\ob{0003},\ob{0004}$. Both determinants are nonzero at the same
reduction. Thus the two loop gauges are identities.

Finally suppose the gauges with second input of depth less than $s$ are
identities. For $S$ of depth $s\ge2$ choose a predecessor $P$.
In $F[A,P,V,C]$ the entire left basis change is now trivial. Invertibility
forces the right basis change to be trivial too. Its summand for $S$ is
$\id\otimes g^{AS}_C$, so $g^{AS}_C$ is the identity. This proves by induction
that the original gauge had the form~\eqref{eq:coboundary}.

\emph{The groups and the conjugates.}
The map from tensor autoequivalences up to isomorphism to permutations of
simples is therefore injective. Its image is $\{1,\pi^2\}$, and only the
identity preserves the braiding. This proves (ii)--(iv).

For (v), write $T$ for the braided lift of $\pi$. We can now see the
connection between the two equivalences in the introduction by composing
\[
 \Tab\xrightarrow{\ T\ }\sigma_5\Tab
     \xrightarrow{\ \sigma_5(T)\ }\sigma_{25}\Tab .
\]
The target has the original F-symbols. On $\Kt$, $\sigma_{25}$ is complex
conjugation. Its braiding must be the reverse,
by Proposition~\ref{prop:twobraidings} and the first entry
of~\eqref{eq:unitcross}, which $\sigma_{25}$ inverts. In particular we have the entrywise identity
\begin{equation}\label{eq:reverseR}
             \overline{R[X,Y,Z]}=R[Y,X,Z]^{-1},
\end{equation}
where the bar over R denotes complex conjugation. As a check,
\file{r\_invariants.py} verifies~\eqref{eq:reverseR} for all $2{,}302$ triples.
Thus the composite
has the same underlying tensor functor as $\Phi$ up to monoidal isomorphism.
Here conjugation of a functor means applying the field automorphism to its
algebraic gauge matrices.

The subgroup generated by $5$ and $27$ modulo $52$ is $H$.
Since $\sigma_{27}$ fixes both tables, composing conjugates of $T$ gives
braided equivalences for every element of $H$. The obstruction at the start
of the proof excludes all remaining elements even for the fusion category.
The index of $H$ is three. Its fixed field is the cubic subfield of $\Kt$.
\end{proof}

\section{Forms over the cubic field}\label{sec:forms}
We have just seen that there are only three distinct braided categories up to
equivalence among the twenty-four conjugates. Can we write down a single
category over the cubic field whose three complex realizations they are?
We have to allow its simple objects to change under extension of scalars.

For a familiar example consider the real representation of $\Z/3$ on the
plane by rotation through $120^\circ$. It is simple over $\mathbb R$. The
commuting matrices are $aI+bJ$, where $J$ is rotation through $90^\circ$,
so the endomorphism algebra is $\C$. After complexification the two eigenlines
are distinct simple summands. We will encounter a second phenomenon too.
A quaternion division algebra becomes a two-by-two matrix algebra over a
splitting field. The corresponding object becomes two copies of \emph{one}
simple object.

\subsection{Forms and semilinear equivalences}
Let $E\subset\Kt$ be the cubic subfield, $E=\Q(\vartheta)$ with
$\vartheta=\zeta_{13}+\zeta_{13}^5+\zeta_{13}^8+\zeta_{13}^{12}$ and
$\vartheta^3+\vartheta^2-4\vartheta+1=0$, and let $s\in\mathrm{Gal}(\Kt/E)$ be
$\zeta_{13}\mapsto\zeta_{13}^5$, the restriction of $\sigma_5$. Then $s$ generates
$\mathrm{Gal}(\Kt/E)\cong\Z/4$, $s^2$ is complex conjugation, and $s|_\kk$ generates
$\mathrm{Gal}(\kk/E)\cong\Z/2$. Let $\mathcal A$ be the fusion category over $\kk$ defined by $F$, with the
labels of Table~\ref{tab:objects}, and $\mathcal A_M=\mathcal A\otimes_\kk M$ for fields $M\supseteq\kk$.
Equipping $\mathcal A_\C$ with the braiding given by $R$ recovers $\Tab$.
Following Etingof and Gelaki~\cite[Definition~3.1]{EtingofGelakiDescent}, a \emph{form} of $\mathcal A_M$
over a subfield $M_0\subseteq M$ is a fusion category $\mathcal D$ over $M_0$ with an $M$-linear monoidal
equivalence $\mathcal D\otimes_{M_0}M\simeq\mathcal A_M$, where $\otimes_{M_0}M$ is extension of scalars
followed by idempotent completion; it is \emph{split} if every simple object of $\mathcal D$ has
endomorphism algebra $M_0$. Braided forms are defined in the same way. The fusion category $\mathcal A$ is
a split form over $\kk$, and by Section~\ref{sec:fields} no smaller field carries a form with the labels
fixed; $E$ is the field of moduli up to relabelling (Theorem~\ref{thm:autoeq}(v)).

For $\gamma\in\mathrm{Aut}(M)$, a $\gamma$-semilinear monoidal autoequivalence of $\mathcal A_M$ is the same
as a monoidal equivalence $\gamma\cdot\mathcal A_M\to\mathcal A_M$~\cite[Remark~3.2]{EtingofGelakiDescent}; if
it acts on simple objects by $p$, it is, in the notation above, a gauge $h$ with
$h\cdot(p\cdot(\gamma\cdot F))=F$. In this direction the braided equivalence $\Tab\to\sigma_5\cdot\Tab$ of
Theorem~\ref{thm:autoeq}(v), which acts by $\pi$, is the inverse of a $\sigma_5$-semilinear braided
autoequivalence acting by $\pi^{-1}=\pi^3$.

\begin{lemma}\label{lem:twisted}
Let $M\supseteq\kk$ and $\gamma\in\mathrm{Aut}(M)$ with $\gamma(\kk)=\kk$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item A $\gamma$-semilinear monoidal autoequivalence of $\mathcal A_M$ acting on simple objects by $p$
exists if and only if $\gamma|_\kk=\id$ and $p\in\{1,\pi^2\}$, or $\gamma|_\kk=s|_\kk$ and
$p\in\{\pi,\pi^3\}$.
\item Two of them acting by the same $p$ are isomorphic by a unique monoidal isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
A semilinear equivalence preserves the dimensions of the spaces $\Hom(X\otimes Y,Z)$, so $p$ is a
fusion ring automorphism, $p=\pi^j$.

(a) If $\gamma|_\kk=\id$ then $\gamma\cdot F=F$, and the statement is Theorem~\ref{thm:autoeq}(ii). If
$\gamma|_\kk=s|_\kk$, then $\gamma\cdot F=\sigma_5\cdot F$, and $\sigma_5\cdot F$ is gauge equivalent to
$\pi\cdot F$ and to $\pi^3\cdot F$ (Theorem~\ref{thm:autoeq}; both gauges are also computed and proved
exactly on all blocks with third leg $V$ by \file{relabel\_exact\_nf.py}, \file{logs/forms\_relabel\_pi1.log}
and \file{logs/forms\_relabel\_pi3.log}, hence on the whole table by Lemma~\ref{lem:Hdetermines}); so
$p=\pi^3$ and $p=\pi$ occur. If $p\in\{1,\pi^2\}$ occurred, then $\gamma\cdot F\sim\pi^{-j}\cdot F\sim F$,
so $\gamma$ would fix $r(V)$, which generates $\kk$. Every other $\gamma|_\kk$ is the
restriction of some $\sigma_a$ with $a\notin H$, and $\sigma_a\cdot F$ is not gauge equivalent to any
$\pi^j\cdot F$ (proof of Theorem~\ref{thm:autoeq}).

(b) If $\Psi,\Psi'$ act by $p$, then $\Psi^{-1}\Psi'$ is $M$-linear
and fixes the simple objects, so it is a gauge $g$ with $g\cdot F=F$. The single-edge, double-loop and depth arguments in
Theorem~\ref{thm:autoeq}(iii) work over $M$. Hence $g$ has
form~\eqref{eq:coboundary}, so $\Psi'\cong\Psi$. A monoidal automorphism of the identity functor is a family of scalars $u_X$ with
$u_Xu_Y=u_Z$ whenever $N_{XY}^Z\ne0$; since $N_{VV}^V=1$, $u_V=1$, and since every simple object is a
summand of a tensor power of $V$, $u=1$. So the isomorphism is unique.
\end{proof}

So for $M/E$ finite Galois with $M\supseteq\kk$, and $\varepsilon\colon\mathrm{Gal}(M/E)\to\mathrm{Gal}(\kk/E)=\Z/2$
the restriction, the isomorphism classes of semilinear monoidal autoequivalences of $\mathcal A_M$ over $E$
form the group $G_M=\{(\gamma,j)\in\mathrm{Gal}(M/E)\times\Z/4:j\equiv\varepsilon(\gamma)\bmod2\}$, and the
monoidal automorphisms of the identity functor are trivial. Let $\Psi_j$ ($j=1,3$) be the $s$-semilinear
monoidal autoequivalence of $\mathcal A_{\Kt}$ acting by $\pi^j$, with gauge entries in $\kk$. Then
$\Psi_j^4$ is $\Kt$-linear and fixes the simple objects, so by Lemma~\ref{lem:twisted}(b) there is a unique
monoidal isomorphism $\Psi_j^4\Rightarrow\id$, given by scalars $u_X=u^{(j)}_X$ with $u_\one=1$. The program
\file{descent\_u.py} computes the gauges of $\Psi_j$ and $\Psi_j^4$ exactly, checks that the gauge of
$\Psi_j^4$ is $u_Xu_Y/u_Z$ on all $1{,}394$ one-dimensional multiplicity spaces (and, modulo a prime, on all
$2{,}302$), and finds $u_{\pi^jX}=s(u_X)$ and $u_X\in E$ for the four $\pi$-fixed $X$. For $j=3$,
\begin{gather*}
u_{\ob{0002}}=\tfrac1{169}(244\vartheta^2+583\vartheta-178),\qquad
u_{\ob{0101}}=\tfrac1{169}(-14876486\vartheta^2-35364425\vartheta+10801957),\\
u_{\ob{0011}}=\tfrac1{28561}(-88526336\vartheta^2-210445056\vartheta+64279808).
\end{gather*}

\subsection{Descending the tensor product}
The permutation part of a descent datum already gives a useful test.
The nontrivial automorphism of $\kk/E$ has order two, whereas both
permutations above it have order four. Thus the split category over
$\kk$ cannot itself descend to $E$. Passing first to $\Kt$ makes a
difference. Its Galois group over $E$ has an element of order four.

\begin{proposition}\label{prop:forms}
Let $M/E$ be finite Galois with $M\supseteq\kk$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Forms of $\mathcal A_M$ over $E$, up to equivalence, correspond to homomorphisms
$\chi\colon\mathrm{Gal}(M/E)\to\Z/4$ with $\chi\equiv\varepsilon\bmod2$; in the form $\mathcal D_\chi$ the
Galois group permutes the simple objects of $\mathcal A_M$ by $\gamma\mapsto\pi^{\chi(\gamma)}$. In
particular $\mathcal A$ has no form over $E$, and no form $\mathcal D$ over $E$ of any $\mathcal A_M$ has
$\mathcal D\otimes_E\kk\simeq\mathcal A$. For $M=\Kt$ there are exactly two forms, $\mathcal D_1$ and
$\mathcal D_3$ ($\chi_j(s)=j$, descent data $\Psi_j$), and they are not equivalent.
\item $\mathcal D_1$ and $\mathcal D_3$ have seven simple objects: the unit, with endomorphism algebra $E$;
one for each $\pi$-orbit of size four, with endomorphism algebra $\Kt$ and base change the sum of the
orbit; and for each $X\in\{\ob{0002},\ob{0011},\ob{0101}\}$ an object $S_X$ with
$S_X\otimes_E\Kt\cong X\oplus X$ whose endomorphism algebra is the quaternion division algebra $B_X$ over
$E$ ramified exactly at the two real places at which $u_X<0$: at $\vartheta\approx-2.651$ and $0.274$ for
$\ob{0002}$, at $-2.651$ and $1.377$ for $\ob{0011}$, at $0.274$ and $1.377$ for $\ob{0101}$ (for both $j$).
No form of $\mathcal A_{\Kt}$ over $E$ is split.
\item Forms of $\mathcal A_M$ over $\kk$ are $\mathcal A$ and, for each quadratic extension
$L=\kk(\sqrt d)\subseteq M$, one form $\mathcal A^{(L)}$, on which $\mathrm{Gal}(L/\kk)$ acts through $\Phi$. Its
simple objects are the unit, one object with endomorphism algebra $L$ for each of the six
$\pi^2$-orbits of size two, and one for each $X\in\{\ob{0002},\ob{0011},\ob{0101}\}$, with endomorphism
algebra the division algebra in the class of the quaternion algebra $(d,u_X)_\kk$. For $L=\Kt$,
$\mathcal A^{(\Kt)}=\mathcal D_j\otimes_E\kk$, and these are $B_X\otimes_E\kk$, ramified at four real places.
\item For a number field $M_0$, $\mathcal A\otimes_\kk\overline\Q$ has a form over $M_0$ if and only if
$M_0\supseteq E$, and a split form if and only if $M_0\supseteq\kk$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By~\cite[Sections~3.2--3.5, 3.7, Propositions~3.5 and~3.8]{EtingofGelakiDescent}, forms over $E$
correspond to splittings $\gamma\mapsto(\gamma,\chi(\gamma))$ of $G_M\to\mathrm{Gal}(M/E)$ together with
coherence data whose obstruction lies in $H^3$ and whose choices form a torsor under $H^2$ of
$\mathrm{Gal}(M/E)$ with coefficients in the monoidal automorphisms of the identity functor; both groups
vanish. Unframed classes are orbits of $\mathrm{Aut}_\otimes(\mathcal A_M)=\{1,\Phi\}$, which is central in
$G_M$, so they agree with framed classes. A form $\mathcal D$ with $\mathcal D\otimes_E\kk\simeq\mathcal A$ would
have $\chi=0$ on $\mathrm{Gal}(M/\kk)$; but for $\varepsilon(\gamma)=1$, $\gamma^2\in\mathrm{Gal}(M/\kk)$ and
$\chi(\gamma^2)=2\chi(\gamma)=2$ (compare~\cite[Example~3.4]{EtingofGelakiDescent}). An equivalence
$\mathcal D_1\simeq\mathcal D_3$ would give $a\in\{1,\Phi\}$ with $a\Psi_1a^{-1}\cong\Psi_3$, impossible as
$\Phi$ is central and $\Psi_1,\Psi_3$ act by $\pi,\pi^3$.

(b) The form is the category of objects $Y$ of $\mathcal A_{\Kt}$ with $\alpha\colon\Psi_j(Y)\to Y$ satisfying
$\alpha\circ\Psi_j(\alpha)\circ\Psi_j^2(\alpha)\circ\Psi_j^3(\alpha)=u$ on $Y$, with the invariant morphisms
\cite[proof of Proposition~3.5]{EtingofGelakiDescent}. An orbit of size four gives a simple object with
endomorphism algebra $\Kt$. For fixed $X$, such an $\alpha$ on $X^{\oplus n}$ is $\alpha\in GL_n(\Kt)$, and
$v\mapsto\alpha\,s(v)$ makes $\Kt^n$ a module over the cyclic algebra $\Lambda_X=(\Kt/E,s,u_X)$ of degree $4$,
whose module endomorphisms are the morphisms of the form. (With the opposite convention $u_X^{-1}$ replaces
$u_X$, which gives the same class below.) At a real place of $E$ the extension $\Kt$ is complex, so the
local invariant is $\tfrac12$ where $u_X<0$ and $0$ where $u_X>0$. The norms of the $u_X$ are divisible only
by $2$ and $13$; $2$ is inert in $\Kt$, with $u_X$ of valuation $0$, $4$ or $8$ there, so the local
invariant at $2$ is $0$; by reciprocity it is $0$ at the prime above $13$ as well. So $[\Lambda_X]$ has order
$2$, hence index $2$ (Albert--Brauer--Hasse--Noether), $\Lambda_X\cong M_2(B_X)$, and the simple object is
$X^{\oplus2}$ with endomorphism algebra $B_X^{\mathrm{op}}\cong B_X$. For the unit $u_\one=1$ and $\Lambda_\one$ is split.

(c) Over $\kk$ the datum sends $\gamma\in\mathrm{Gal}(M/\kk)$ nontrivial on $L$ to the $\gamma$-semilinear
autoequivalence acting by $\pi^2$ with the gauge of $\Psi_j^2$ (entries in $\kk$); its square has the same
scalars $u_X$, and the stabilizer acts through the nontrivial automorphism
$\tau$ of $L/\kk$. The crossed product has generator $t$ with $t^2=u_X$ and
$t\ell=\tau(\ell)t$ for $\ell\in L$. This is the quaternion algebra $(d,u_X)_\kk$. For $L=\Kt$,
$\chi_j(s^2)=2$, so $\mathcal A^{(\Kt)}=\mathcal D_j\otimes_E\kk$; $d=(\zeta_{13}-\zeta_{13}^{-1})^2$ is
totally negative, so $(d,u_X)_\kk$ is ramified at the four real places over those of $B_X$.

(d) If $M_0\not\supseteq E$, some $\gamma$ fixing $M_0$ restricts on $\kk$ to $\sigma_a$, $a\notin H$, and by
Lemma~\ref{lem:twisted} there is no semilinear autoequivalence over $\gamma$, so no
form~\cite[Section~3.2]{EtingofGelakiDescent}. If $M_0\supseteq E$, take $\chi_1$ composed with the restriction
$\mathrm{Gal}(M/M_0)\to\mathrm{Gal}(\Kt/E)$, for $M\supseteq M_0\Kt$ finite Galois over $\Q$. In a split form every simple object of $\mathcal A_M$ is
fixed, so $\chi=0$ and $\varepsilon=0$ on $\mathrm{Gal}(M/M_0)$, that is $M_0\supseteq\kk$.
\end{proof}

The signs, Hasse invariants and indices are computed in PARI/GP by \file{brauer.gp} (written by
\file{brauer.py}); its \texttt{alghassei}, \texttt{alghassef} and \texttt{algindex} agree with the argument
above, and the signs, norms and the valuations at $2$ were also recomputed independently from the values of
$u_X$.

\subsection{Descending the braiding}
We can now ask which of the two choices of permutation respects the
crossing. The direction of the semilinear equivalence matters here.

\begin{proposition}\label{prop:braidedforms}
Let $c$ be the braiding of $\mathcal A_{\Kt}$ given by $R$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For $\gamma\in\mathrm{Gal}(\overline\Q/E)$ there is exactly one braided $\gamma$-semilinear
autoequivalence of $(\mathcal A_{\overline\Q},c)$ up to isomorphism; it acts by $1$, $\pi^3$, $\pi^2$, $\pi$
according as $\gamma|_{\Kt}=1,s,s^2,s^3$. In particular $\Psi_3$ is braided and $\Psi_1$ transports $c$ to
$c^{\mathrm{rev}}$.
\item For a number field $M_0$, $(\mathcal A_{\Kt},c)$ has a braided form over $M_0$ if and only if
$M_0\supseteq E$, and it is unique up to braided equivalence. Over $E$ it is $\mathcal D_3$ with the
descended braiding, and $\mathcal D_1$ admits no braiding; over $\kk$ it is $\mathcal A^{(\Kt)}$. A split braided
form exists over $M_0$ if and only if $M_0\supseteq\Kt$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A $\gamma$-semilinear monoidal autoequivalence acting by $\pi^j$ transports $c$ to $c$ or to
$c^{\mathrm{rev}}$ (Proposition~\ref{prop:twobraidings}), and it is braided if and only if
$R[\pi^jX,\pi^jX,\pi^jZ]=\gamma(R[X,X,Z])$ on the $100$ one-dimensional spaces. With $\gamma|_{\Kt}=\sigma_a|_{\Kt}$
the inverse of the braided lift $T$ in Theorem~\ref{thm:autoeq} gives
$j=3$ when $a=5$. Its successive semilinear powers give $j=2,1,0$ for
$a\equiv12,8,1\pmod{13}$, respectively (also checked at all $24$ roots modulo a prime by \file{descent\_u.py}). Uniqueness
follows from Lemma~\ref{lem:twisted}(b). (b) By~\cite[Section~3.9]{EtingofGelakiDescent} braided forms are
classified in the same way with braided autoequivalences, whose classes over $E$ map isomorphically onto
the Galois group by (a); so there is exactly one splitting, $\chi(s)=3$. A braiding on a form is a
braiding of $\mathcal A_{\Kt}$ invariant under the descent datum; $c$ and $c^{\mathrm{rev}}$ are invariant
under $\Psi_3$ and exchanged by $\Psi_1$. A split braided form fixes the labels, so $\gamma|_{\Kt}=1$ for all
$\gamma$ fixing $M_0$.
\end{proof}

Thus the three braided equivalence classes of Galois conjugates in Theorem~\ref{thm:autoeq}(v) are the base
changes of the single braided fusion category $\mathcal D_3$ over $E$ along the three embeddings $E\to\C$.
The field of moduli up to relabelling, $E$, is a field of definition, but only of non-split forms; split
forms need $\kk$ for the fusion category and $\Kt$ for the braided category.

\section{Can we remove the denominators at 13?}\label{sec:integrality}
A denominator in a particular table might just reflect a poor choice of basis.
We will see that two entries suffice to rule out every choice, even if we
allow a field extension and change the bases of the unit maps.

In $\K=\Q(i,\zeta_{13})$ the prime $13$ factors as $13=\mathfrak P_1^{12}\mathfrak P_2^{12}$
($13$ splits in $\Q(i)$ and is totally ramified in $\Q(\zeta_{13})$). Let $v$ denote either of the
two valuations, normalised by $v(13)=1$, extended to any finite extension of $\K$.

\begin{lemma}\label{lem:qint}
For $0<n<26$, $v([n])=1/12$ if $n$ is even and $v([n])=0$ if $n$ is odd. Consequently
\[
v(d_\lambda)=\tfrac1{12}\Bigl(\#\{\alpha>0:(\lambda+\rho,\alpha)\text{ even}\}-\#\{\alpha>0:(\rho,\alpha)\text{ even}\}\Bigr).
\]
\end{lemma}

\begin{proof}
$q^n-q^{-n}=q^{-n}(\zeta_{26}^n-1)$ with $\zeta_{26}=q^2$. For $0<n<26$ the root of unity
$\zeta_{26}^n$ has order $13$ if $n$ is even and order $26$ or $2$ if $n$ is odd. Now
$1-\xi$ has valuation $1/12$ for $\xi$ of order $13$, and is a unit at $13$ for $\xi$ of order $26$
($1-\xi=1+\xi'$ with $\xi'$ of order $13$, and $\prod(1+\xi')=\Phi_{13}(-1)\cdot(-1)^{12}=1$) or
$2$. The denominator $q-q^{-1}$ is a unit. For the dimension formula note that all pairings
$(\lambda+\rho,\alpha)$ for $\lambda$ in the alcove lie in $(0,26)$.
\end{proof}

For $\lambda=\ob{0011}$ all $24$ pairings $(\lambda+\rho,\alpha)$ are even, while $16$ of the
$(\rho,\alpha)$ are, so $v(d_{\ob{0011}})=8/12=2/3$; for the other $15$ simple objects $v(d_\lambda)=0$
(Table~\ref{tab:objects}). Independently, the $13$-adic valuation of $N_{\K/\Q}(d_{\ob{0011}})$ is
$16=12\cdot(2/3+2/3)$, and that of the other norms is $0$ (\file{exact\_checks.py}). Explicitly,
in the basis $1,c_1,\dots,c_{11}$ of $\Lf$, $c_k=\zeta^k+\zeta^{-k}$,
\[
d_{\ob{0011}}=7+14c_2-4c_4+4c_6+14c_{10},\qquad
\frac1{d_{\ob{0011}}}=\frac{2c_2+2c_{10}-5}{13}.
\]

\begin{proposition}\label{prop:integrality}
Let $\tilde F$ be obtained from the F-symbols of Theorem~\ref{thm:main} by any gauge
transformation, with the $g^{XY}_Z$ invertible matrices over any finite extension $L$ of $\K$. Then
for each prime of $L$ above $13$ some F-symbol of $\tilde F$ is not integral at that prime.
\end{proposition}

\begin{proof}
Let $X=\ob{0011}$, so $N_{XX}^\one=1$ and $N_{X\one}^X=N_{\one X}^X=1$. Write $a=g^{XX}_\one$,
$b=g^{\one X}_X$, $c=g^{X\one}_X$, scalars. By~\eqref{eq:gauge-scalar},
\begin{align*}
\tilde F[X,X,X,X]_{(\one,0,0),(\one,0,0)}&=\frac{ab}{ac}\,F[X,X,X,X]_{(\one,0,0),(\one,0,0)}
=\frac bc\cdot\frac1{d_X},\\
\tilde F[X,\one,X,\one]_{(X,0,0),(X,0,0)}&=\frac{ca}{ba}\,F[X,\one,X,\one]_{(X,0,0),(X,0,0)}=\frac cb,
\end{align*}
using $F[X,X,X,X]_{(\one,0,0),(\one,0,0)}=1/d_X$ and $F[X,\one,X,\one]=1$ in our data. The product
of the two entries is $1/d_X$, of valuation $-2/3$, so they cannot both be integral.
\end{proof}

The object \ob{0011} is the only one whose dimension is divisible by the primes above $13$.

\subsection{Open question}
For which primes $\mathfrak p$ of $\K$ is there a gauge in which all F-symbols of $\Tab$ are
$\mathfrak p$-integral? By Proposition~\ref{prop:integrality} the primes above $13$ are not among them.

\section{Computing the candidate matrices}\label{sec:construction}

The preceding proofs start from the table. We now describe how we found it.
The comparisons with quantum group modules in this section motivate the
choice of entries. None is needed to deduce the results about $\Tab$ from
those entries.

We explain the calculation first in the language of the quantum group category.
Our implementation performs the linear algebra over $\F_p$, with $p\equiv1\bmod52$
and a choice of primitive 52nd root. When describing these runs we use $q$ for
the chosen root in $\F_p$. We use the characteristic-zero fusion rules as a target.
We will not need a theorem identifying categories of modules in the two characteristics.

The difficulty is already visible in Table~\ref{tab:objects}. Some ordinary modules
have tens of thousands of dimensions. We would rather avoid taking tensor products
of two of them. Instead we only tensor on the right by $V$. For example, a basis
map $C\to (A\otimes V)\otimes V$ can be specified by two successive edges
$A\to B\to C$ in the fusion graph, including a choice of copy on a multiple edge.
The crossing of the last two strands acts on this little space of paths.
Computing these actions, and the analogous actions of a few other maps, is the
only part for which we need quantum group modules.

\subsection{The path model}\label{sec:paths}
Let $\cC=\CF$ and $V=L(\ob{0001})$. For simple $A,B$ with $N_{AV}^B\ne0$ we call a basis vector
$e\in\Hom(B,A\otimes V)$ an \emph{edge} $A\to B$; there are $N_{AV}^B\in\{1,2\}$ of them
(Table~\ref{tab:graph}). For a simple object $X$ and $n\ge0$ let $P_X(n)$ be the vector space with
basis the edge paths
\[
X=Z_0\xrightarrow{e_1}Z_1\xrightarrow{e_2}\cdots\xrightarrow{e_n}Z_n ,
\]
and $P_X(T,n)$ the span of the paths ending at $T$. The path corresponds to the morphism
\[
(e_1\otimes\id_{V^{\otimes(n-1)}})\circ(e_2\otimes\id_{V^{\otimes(n-2)}})\circ\cdots\circ e_n
\in\Hom(T,X\otimes V^{\otimes n}),
\]
and by semisimplicity these morphisms form a basis of $\Hom(T,X\otimes V^{\otimes n})$. A
morphism $f:V^{\otimes n}\to V^{\otimes m}$ therefore acts on path spaces by
$\id_X\otimes f:P_X(T,n)\to P_X(T,m)$, for every base $X$ and end point $T$. The following
generators suffice: the braiding $\sigma_i$ of the strands $i,i+1$, the cup and cap of $V$
inserted or applied at position $i$, and the trivalent split $t:V\to V\otimes V$ and merge
$m:V\otimes V\to V$. Each acts \emph{locally}: by the interchange law, applying
$\id\otimes\sigma_i\otimes\id$ to a path changes only the two steps $Z_{i-1}\to Z_i\to Z_{i+1}$,
replacing the two-step path $Z_{i-1}\to Z_i\to Z_{i+1}$ by its image in
$\Hom(Z_{i+1},Z_{i-1}\otimes V\otimes V)$, which is a combination of two-step paths from
$Z_{i-1}$ to $Z_{i+1}$. Similarly the cup at a vertex $Z_i$ inserts a combination of two-step
paths $Z_i\to B\to Z_i$, the cap contracts a two-step path $Z_i\to B\to Z_i$ to a multiple of the
empty path at $Z_i$, the split replaces one step by a combination of two-step paths with the same
end points, and the merge does the opposite. So all generators act by sparse matrices determined
by the following finite data, which we call the \emph{cells}: for all simple $A,C$, with
$P(A\to C,2)$ the span of the two-step paths $A\to B\to C$,
\begin{itemize}[leftmargin=2em]
\item the matrix $\sigma^{(A,C)}$ of $\id_A\otimes c_{V,V}$ on $P(A\to C,2)$;
\item the vector $\mathrm{cup}^{(A)}\in P(A\to A,2)$ and the functional $\mathrm{cap}^{(A)}$ on
$P(A\to A,2)$;
\item the matrices of $\id_A\otimes t$ from edges $A\to C$ to $P(A\to C,2)$, and of $\id_A\otimes
m$ in the other direction.
\end{itemize}
For $\CF$ these are $4{,}472$ numbers.

\subsection{Modules over finite fields}\label{sec:modules}
We use the quantum group $\Uq$ with generators $E_i,F_i,K_i^{\pm1}$ in the conventions of
Jantzen's book~\cite{Jantzen} (we state them explicitly): $K_iE_jK_i^{-1}=q^{(\alpha_i,\alpha_j)}E_j$,
$[E_i,F_j]=\delta_{ij}(K_i-K_i^{-1})/(q_i-q_i^{-1})$ with $q_i=q^{(\alpha_i,\alpha_i)/2}$,
\[
\Delta(E_i)=E_i\otimes1+K_i\otimes E_i,\qquad \Delta(F_i)=F_i\otimes K_i^{-1}+1\otimes F_i,
\]
over $\F_p$, where $q$ is a primitive $52$nd root of unity in $\F_p$. Divided powers are not needed:
in all modules we construct, every $\alpha_i$-string of weights has length less than the order of
$q_i^2$ ($13$ for long and $26$ for short roots), so the quantum integers that occur are invertible.

A module $L(\lambda)$ is built from the top, weight space by weight space. If bases
of the weight spaces $L_{\nu+\alpha_j}$ are known, together with the matrices of all $E_i$ between
them, the candidates for $L_\nu$ are the vectors $F_jb$ with $b$ a basis vector of
$L_{\nu+\alpha_j}$. The matrix of each $E_i$ on a candidate $F_jb$ follows from the commutation
relation, and a linear combination of candidates is zero in the simple module if and only if it
is annihilated by every $E_i$. So $L_\nu$ is the quotient of the span of the candidates by the
kernel of the stacked matrix of the $E_i$, and we take as basis the pivot candidates of its row
echelon form. This constructs the simple quotient of the Verma module, truncated at a fixed depth
below the top weight. The dimension of every weight space constructed is compared with
Freudenthal's formula for the classical character (see~\cite{Humphreys}), so the modules
are the Weyl modules, which are simple at this root for the weights we use (the closed alcove).
Every basis vector is $F_j$ applied to a basis vector one level up, which defines, for any module
$M$ and vector $m$ of weight $\lambda$ annihilated by the $E_i$, the $U^-$-module map
$L(\lambda)\to M$ sending the top vector to $m$: it is computed by applying the same words in the
$F_j$ to $m$.

\subsection{Cells from the quantum group}\label{sec:cells}
Consider the path $\ob{0004}\to\ob{0005}\to\ob{0004}$ before taking the
semisimple quotient. The first step can reach the highest weight $\ob{0005}$,
and self-duality of $V$ gives the return channel. But $\ob{0005}$ lies on the
wall. The path factors through a negligible module, and must disappear from
our answer. We explain how to discard such paths \emph{after} applying a local
operator, when its output has been expanded in a basis.

We realise edges as highest weight vectors. An edge $e:L(B)\to L(A)\otimes
V$ is determined by the image of the top vector of $L(B)$, a vector of weight $B$ in
$L(A)\otimes V$ annihilated by all $E_i$. Two-step paths $A\to B\to C$ are vectors of weight $C$
in $L(A)\otimes V\otimes V$ annihilated by all $E_i$. Such vectors are computed from their
components along the top vector $v_A$ of $L(A)$: if $y$ is a
highest weight vector of weight $C$ in $L(A)\otimes W$, write $\tau(y)\in W_{C-A}$ for the
coefficient of $v_A$. Then $\tau$ is injective on highest weight vectors (the lower components are
forced by the equations $\Delta(E_i)y=0$, solved weight by weight downwards), and $\tau$ commutes
with every operator acting on $W$ alone. For $W=V\otimes V$ this reduces all computations to the
$676$-dimensional space $V\otimes V$, in fact to its weight space $(V\otimes V)_{C-A}$.

The image $\tau\bigl((e_1\otimes\id_V)\circ e_2\bigr)$ of a two-step path is computed as follows.
Since $\Delta(F_j)=F_j\otimes K_j^{-1}+1\otimes F_j$ and $F_j$ lowers weights in the first factor,
$\tau(F_jx)=F_j\tau(x)$ for $x\in L(A)\otimes V$; hence $\tau\circ e_1:L(B)\to V$ is the
$U^-$-module map sending the top vector of $L(B)$ to $\tau(e_1)$, computed by the words in the
$F_j$ that define the basis of $L(B)$ (Section~\ref{sec:modules}). Then
$\tau((e_1\otimes\id)e_2)=((\tau\circ e_1)\otimes\id_V)(e_2)$, with $e_2$ the highest weight
vector of weight $C$ in $L(B)\otimes V$.

\emph{Negligible morphisms.} Here is the characteristic-zero argument behind the algorithm.
The constituents of $L(A)\otimes V$ lie in the closed alcove, since
every weight of $V$ has level at most $1$; those of level $5$ lie on the wall $(\lambda+\rho,\theta)=26$
and have quantum dimension zero. By the linkage principle $L(A)\otimes V$ is the direct sum of its
constituents. Hence the space of highest weight vectors of weight $C$ in $L(A)\otimes V\otimes V$
is spanned by the two-step paths through $B$ in the open alcove together with the vectors
$(e\otimes\id_V)\circ f$, where $e:L(B)\to L(A)\otimes V$ with $B$ on the wall and $f$ runs over
the highest weight vectors of weight $C$ in $L(B)\otimes V$. The second kind of vector is a
morphism $L(C)\to L(A)\otimes V\otimes V$ that factors through the negligible object $L(B)$, so it
is negligible. We compute both kinds of vectors through $\tau$ and check that together they have
rank equal to the classical multiplicity of $L(C)$ in $L(A)\otimes V\otimes V$, for every pair
$(A,C)$. To apply an operator $\id_A\otimes f$ ($f$ an endomorphism of $V\otimes V$, or a map from
$V$ or to $V$) to a path, we apply $f$ to its $\tau$-image in $V\otimes V$, expand the result in
this basis, and discard the coefficients of the negligible vectors. This is the action of $f$ in
the semisimple quotient, in the path basis.

\emph{The generators on $V\otimes V$.} The module $V\otimes V$ is semisimple at $q$ (its five
constituents lie in the open alcove), and we compute its decomposition explicitly. The braiding
is
\[
c_{V,V}=\sum_W\epsilon_W\,q^{((W,W+2\rho)-2(V,V+2\rho))/2}\,\pi_W
\]
with $\pi_W$ the projection on the summand $W$ and $\epsilon_W=+1$ on the summands of $S^2V$
($\one$, $V$, $L(\ob{0002})$) and $-1$ on those of $\Lambda^2V$ ($L(\ob{0010})$, $L(\ob{1000})$);
the eigenvalues are $q^{-24},q^{-12},q^2,-1,-q^{-6}$ respectively. Balancing gives the square $\theta_W/\theta_V^2$ on each summand.
We take the indicated signs from the classical decomposition as input to the
algorithm. We check the Yang--Baxter equation on $V^{\otimes3}$. The cup is the invariant vector of
$V\otimes V$ and the cap the invariant functional with $\mathrm{cap}(\mathrm{cup})=1$; the
zigzag composite is then a scalar $z$, and we rescale the cap by $z^{-1}$, so that the zigzag is
the identity and the loop is $z^{-1}$. The split $t$ is the inclusion of the summand $V$ of
$V\otimes V$ (determined by its highest weight vector) and the merge $m$ is the projection with
$mt=\id_V$.

\emph{Gauge of the edges.} The basis of $\Hom(B,A\otimes V)$ is chosen so that the
$\tau$-images, which lie in $V_{B-A}$ (of dimension at most $2$), form a reduced echelon basis.

\emph{Checks.} At every base $A$ we verify the braid relation on
$P_A(3)$, the minimal polynomial of $\sigma$, both zigzag identities, naturality of the merge
and of the cup with respect to the braiding, and the theta graph. The curl is $q^{24}=\theta_V$
and the loop is the quantum dimension $d_V$. The whole step takes about $10$ seconds.

\subsection{Simple objects as idempotents}\label{sec:idempotents}
How can we pick out one particular copy of a simple object inside a tensor
power? Consider $V\otimes V$. The twist almost separates its five summands.
The unit and $\ob{0002}$ both have twist $1$. But we already know how to
project onto the unit, using the cup and the cap. Remove that copy first when
selecting $\ob{0002}$. Below, the available summands at that step are understood
to exclude the removed copy.

For each non-unit simple $S$ of depth $s$ we choose a \emph{spectral path} $\gamma_S=(\one=Z_0,V=Z_1,
Z_2,\dots,Z_s=S)$ in the fusion graph of $V$ such that every step $Z_{k-1}\to Z_k$ has
multiplicity one and $\theta_{Z_k}$ differs from the twists of all other constituents of
$Z_{k-1}\otimes V$. Let
$\Theta_k=\theta_V^k(\sigma_1\sigma_2\cdots\sigma_{k-1})^k$ be the ribbon twist of $V^{\otimes k}$
(the full twist braid times $\theta_V^{\otimes k}$), acting on the first $k$ strands; it acts on a
summand $Z$ of $V^{\otimes k}$ by $\theta_Z$. Define
\[
p_S=\prod_{k=2}^{s}\ \prod_{t}\frac{\Theta_k-t}{\theta_{Z_k}-t},
\]
the inner product over the distinct twists $t\ne\theta_{Z_k}$ of the other constituents of
$Z_{k-1}\otimes V$, the factors for smaller $k$ applied first. This is an idempotent in
$\End(V^{\otimes s})$ with image a copy of $S$: on the image of $p_{Z_{k-1}}\otimes\id_V$, the
operator $\Theta_k$ acts on the summand $B$ of $Z_{k-1}\otimes V$ by $\theta_B$, and the Lagrange
factor keeps the summand $Z_k$. At the base $\one$, $p_S$ is the projection on the single path
$\gamma_S$. One exception is needed: $\theta_{\ob{0002}}=\theta_\one=1$, so at the second step
we first remove the unit summand of $V\otimes V$ with $1-\mathrm{cup}\circ\mathrm{cap}$ (with the
raw cap, $\mathrm{cap}(\mathrm{cup})=1$). With this, every spectral path has length equal to the
depth. We write $\iota_S:S\to V^{\otimes s}$ and $\pi_S:V^{\otimes s}\to S$ for the inclusion and
projection with $\iota_S\pi_S=p_S$.

\subsection{Auxiliary bases of the multiplicity spaces}\label{sec:gaugefix}
For an object denoted by a capital letter, use the corresponding lower-case
letter for its depth. For the unit take the empty path and the identity projector.
For simple $X,S,T$, the space $\Hom(T,X\otimes S)$ is identified with the image of
$\id_X\otimes p_S$ on $P_X(T,s)$, a subspace of dimension $N_{XS}^T$ of the space spanned by the
paths of length $s$ from $X$ to $T$. As auxiliary basis we take its reduced echelon basis with respect
to the following order of paths: by end point (in the order of Table~\ref{tab:objects}), then
lexicographically by the sequence of vertices (as Dynkin label tuples) and then of edge indices.
These are the splitting maps $\psi^{XS}_{T,l}$, $0\le l<N_{XS}^T$, used to compute both the associator and the braiding. The
basis depends only on the subspace and the order; to find it we apply $\id_X\otimes p_S$ to
$N_{XS}^T+3$ random vectors and check that the rank is $N_{XS}^T$. All $2{,}302$ images have the
fusion dimension, so the construction reproduces the fusion rules.

\subsection{F-symbols with third leg \texorpdfstring{$V$}{V}}\label{sec:H}
In the \emph{splitting convention} the associator is described by matrices $G$ with
\[
(\psi^{XY}_{R,i}\otimes\id_W)\circ\psi^{RW}_{T,j}=\sum_{S,k,l}G[X,Y,W,T]_{(R,i,j),(S,k,l)}\,
(\id_X\otimes\psi^{YW}_{S,k})\circ\psi^{XS}_{T,l}
\]
(both sides in $\Hom(T,X\otimes Y\otimes W)$). For $W=V$ both bases can be written in the path
model at base $X$. The left basis vectors are concatenations: the path
$\psi^{XY}_{R,i}\in P_X(R,y)$ followed by the edge $R\to T$ given by $\psi^{RV}_{T,j}$. For the
right basis we need the morphism $\id_X\otimes\psi^{YV}_{S,k}$, realised on tensor powers of $V$
as
\[
\Phi_k=(\iota_Y\otimes\id_V)\circ\psi^{YV}_{S,k}\circ\pi_S:V^{\otimes s}\to V^{\otimes(y+1)} .
\]
It is characterised by its value at the base $\one$, where $\pi_S$ maps the path $\gamma_S$ to
the generator of $S$ and $\Phi_k\gamma_S$ is the path $\gamma_Y$ followed by the $k$-th edge
$Y\to S$. To realise $\Phi_k$ at an arbitrary base we take random words $w$ in the generators
(braidings, splits, cups and merges) from $V^{\otimes s}$ to $V^{\otimes(y+1)}$, compress them to
$(p_Y\otimes\id_V)\circ w\circ p_S$, which lie in the $N_{YV}^S$-dimensional space
$\Hom(S,Y\otimes V)$, evaluate them at the base $\one$ until $N_{YV}^S$ independent ones are
found, and take the linear combination that maps $\gamma_S$ to $\gamma_Y$ followed by the $k$-th
edge. Applying this combination at the base $X$ to the basis $\psi^{XS}_{T,l}$ gives the right
basis vectors, and $G[X,Y,V,T]$ is obtained by solving a linear system. The words only serve to
span $\Hom(S,Y\otimes V)$, and the result does not depend on them (two different random seeds give
identical results). There are $3{,}451$ such matrices, with $399{,}516$ entries, the largest of size $78$. We write
$F[X,Y,V,T]=(G[X,Y,V,T]^{-1})^{\mathsf T}$ for the same matrices in the fusion-map convention of
Section~\ref{sec:conventions} (see Section~\ref{sec:convchange}).

\subsection{The normal form}\label{sec:nfrule}
An echelon basis depends on the path coordinates. To compare calculations at
different roots we would prefer to choose bases using just the associator.
Start with the rescalings from Section~\ref{sec:four}. We can make a nonzero
entry equal to $1$ if its multiplier contains a fresh variable to the first
power. A square would require choosing a square root. We keep track of the
exponents because we want the rule to work over the ground field.

A gauge transformation (Section~\ref{sec:conventions}) is a family of invertible matrices
$g^{XY}_Z$; we only use unit-preserving ones, $g^{XY}_Z=1$ when $X$ or $Y$ is the unit. The
normalizing gauge $g$ is determined from the F-symbols with third leg $V$ by
the following rule. We call $\mathrm{NF}(F)=g\cdot F$ the \emph{normal form}. We visit objects in lexicographic order of their Dynkin labels.
Within each block we use the stored row and column orders.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Depth and parents.} The depth of $S$ is its distance from $\one$ in the fusion graph of
$-\otimes V$. For depth at least $2$, the parent $P(S)$ is the first object $P$ of depth one less with
$N_{PV}^S=1$.
\item \emph{One-dimensional edges.} The unknowns are the scalars $x_t=g^{AV}_C$ for the spaces
$t=(A,V,C)$ with $A\ne\one$ and $N_{AV}^C=1$. Run over the blocks $F[A,V,V,C]$, $A\ne\one$, in order
of $(A,C)$, over the columns $(Z',0,0)$ with $Z'\in\{\one,V\}$ (and $N_{AV}^C=1$ if $Z'=V$), and over
the rows $(Z,0,0)$ with $N_{AV}^Z=N_{ZV}^C=1$, keeping the nonzero entries. By~\eqref{eq:gauge-scalar}
each such entry is multiplied by a monomial in the unknowns, with integer exponent vector $D_e$.
Reduce each $D_e$ in turn by the pivot rows found so far; if the result is nonzero it must contain a
coefficient $\pm1$, and its first such variable becomes a new pivot. The gauge is $x_t=1$ for the
non-pivot variables and, for the pivot variables, the values (solved in reverse order) that make every
pivot entry equal to $1$.
\item \emph{Two-dimensional loops} $\Hom(A\otimes V,A)$, for $A=\ob{0011},\ob{0012}$. For one-dimensional
neighbours $C$ the vectors $(F[A,V,V,C]_{(A,i,0),(V,0,0)})_{i=0,1}$, divided by $g^{VV}_V$, transform by
the $2\times2$ gauge matrix of the loop; for the first pair of such vectors (in the order of $C$)
with nonzero determinant, the gauge matrix is the inverse of the matrix with these two columns, so
that the two vectors become the standard basis vectors.
\item \emph{Second legs of depth at least $2$}, in order of depth, then of $S$, then of $A\ne\one$,
then of $C$: let $M$ be the block of columns $(S,0,l)$ of $F[A,P(S),V,C]$, with the gauges fixed so far
applied and divided by $g^{P(S)V}_S$. Its pivot rows are the lexicographically first maximal set of
linearly independent rows, and $g^{AS}_C$ is the submatrix of $M$ on these rows; since $g^{AS}_C$
acts on these columns by its inverse (Section~\ref{sec:conventions}), the normalised block is the
identity on the pivot rows.
\end{enumerate}
In the runs used here step (2) gave $467$ nonzero entries in $89$ variables
and $74$ unit pivots. We stored the choices at one root and repeated the selection
at every other root, checking agreement. We use the word \emph{normal} for
the following reason. The scalar equations have a connected kernel of dimension
$15$, since all pivots are units. Rescaling each non-unit object by $u_X$ gives
edge scalars $u_Au_V/u_C$ in this kernel. They form the whole kernel over an
algebraic closure. Indeed $u_V$ is recovered from the loop at $V$, and the other
$u_C$ are recovered successively along single edges from $V$.
Thus the two tori have the same dimension and the rescaling has an inverse
on its image given by monomials, also over the original field.

These object rescalings fix the entire table. After removing them, the
two independent vectors in step (3) determine each loop basis uniquely.
At step (4) the remaining freedom acts on the selected columns by an invertible
matrix on the right. It preserves all row dependencies, so the first independent
rows are intrinsic and making their square submatrix the identity removes
that freedom. This proves independence of the starting bases whenever the
stated pivot tests succeed. The rule uses field operations and zero tests,
so it also commutes with field automorphisms.

\subsection{The pentagon recursion}\label{sec:recursion}
All other F-symbols follow from those with third leg $V$ by the pentagon
equation~\eqref{eq:pentagon-matrix}. The recursion is applied once, to the normal form of the
F-symbols with third leg $V$ (in the splitting convention, $G=(\mathrm{NF}(F)^{-1})^{\mathsf T}$),
so that its output is the whole table in the normal-form gauge. The pentagon equation has the same
shape $M_1M_2=N_1N_2N_3$ for the $G$-blocks. For each simple $S\ne\one$
let $S'$ be the predecessor of $S$ on its spectral path, so that $S$ is a summand of $S'\otimes V$
with multiplicity one.
\begin{enumerate}[label=Step \arabic*.,leftmargin=4.5em]
\item (Second leg $V$.) For the five-tuple $(X,V,W',V,E)$, solve
$M_2=M_1^{-1}N_1N_2N_3$. The blocks of $M_2$ are $G[X,V,R,E]$ for all $R$ in $W'\otimes V$, and
the factors on the right involve only F-symbols with third leg $V$ and $G[X,V,W',\cdot]$, of
smaller depth of the third leg. By induction on the depth of $W$ this gives all $G[X,V,W,E]$.
\item (General.) For the five-tuple $(X,Y',V,W,E)$, solve $N_2=N_1^{-1}M_1M_2N_3^{-1}$. The blocks
of $N_2$ are $G[X,T,W,E]$ for all $T$ in $Y'\otimes V$, and the other factors involve F-symbols
with third leg $V$, second leg $V$ (Step 1), and second leg $Y'$ of smaller depth. By induction on
the depth of the second leg this gives everything.
\end{enumerate}
Only the rows of the products that are needed are formed. The F-matrices with a unit leg are set
to identities. Each step produces the blocks for every $R$ (respectively $T$) in $W'\otimes V$
(respectively $Y'\otimes V$) and every multiplicity copy, giving several consistency tests.
The off-diagonal
blocks must vanish, the copies must agree, blocks already known (from smaller depth, the unit legs
or the family with third leg $V$) must be reproduced, and blocks of the same depth reached from
different predecessors must agree; there were no failures. For $G[X,\cdot,
\cdot,\cdot]$ Step 2 uses only blocks with the same first leg $X$ besides the families with second or
third leg $V$, so the table can be computed one first leg at a time; with this, all $58{,}740$
matrices take about $640$ seconds on one core per prime and root of unity, after about $150$
seconds for the cells, the family with third leg $V$ and its normal form.

\subsection{R-symbols}\label{sec:Rsym}
In the splitting convention, $c_{X,Y}\circ\psi^{XY}_{Z,i}=\sum_jR^{\mathrm s}[X,Y,Z]_{i,j}\,
\psi^{YX}_{Z,j}$. At the base $\one$, the vector $(\iota_X\otimes\iota_Y)\circ\psi^{XY}_{Z,i}$ is
the path $\gamma_X$ followed by the $i$-th basis vector of $P_X(Z,y)$, and $c_{X,Y}$ corresponds
to the positive braid $c_{V^{\otimes x},V^{\otimes y}}$ on $x+y$ strands. So $R^{\mathrm s}$ is
obtained by applying a braid word to $N_{XY}^Z$ path vectors and expressing the results in the
paths $\gamma_Y$ followed by the basis of $P_Y(Z,x)$. This gives the R-symbols in the auxiliary bases;
the normal-form gauge $g$ of Section~\ref{sec:nfrule} is then applied modulo $p$,
$R[X,Y,Z]\mapsto g^{YX}_ZR[X,Y,Z](g^{XY}_Z)^{-1}$ in the fusion-map convention. At $q^{-1}$ the algorithm reuses $g$ and recomputes the cells and the R-symbols.
This exploits the expected reality of the gauge. The reconstructed matrices
will be tested independently.

\subsection{Change of convention}\label{sec:convchange}
The fusion maps of Section~\ref{sec:conventions} are the dual bases of the splitting maps,
$\phi^{XY\to Z}_i\circ\psi^{XY}_{Z,j}=\delta_{ij}\id_Z$. Then
\[
F[X,Y,W,T]=\bigl(G[X,Y,W,T]^{-1}\bigr)^{\mathsf T},\qquad R[X,Y,Z]=R^{\mathrm s}[X,Y,Z]^{\mathsf T}
\]
The normal form and all data files and statements in this paper refer to the fusion-map
convention.

\subsection{Dimensions and twists}
The trace of $p_X$ at the base $\one$, computed with nested cups and caps, is the quantum
dimension $d_X$ for every $X$, and the twists recomputed from the R-symbols are
$q^{(X,X+2\rho)}$, both modulo primes. These are checks on the construction. We determine the spherical structure
of the resulting category in Section~\ref{sec:modularity}.

\subsection{Specialization and Galois action}
For $p\equiv1\bmod52$ there are $24$ choices of a primitive root $z$ in $\F_p$.
Each gives a homomorphism $\Z[\zeta]\to\F_p$ by $\zeta\mapsto z$, which extends
to fractions with denominator nonzero at $z$. The map at $z^w$ is the map at
$z$ preceded by $\sigma_w$ on the cyclotomic ring. Consequently a fixed sequence
of field operations specializes at every root where its divisions make sense.
A pivot choice requires extra care. A nonzero entry can vanish on reduction,
changing the sequence of operations. We record the pivots and compare them
between runs. Agreement of the recorded choices is a useful test, but does not
supply a height bound for the characteristic-zero construction.

\section{Exact reconstruction}\label{sec:reconstruction}

\subsection{Primes and roots}
We use primes $p\equiv1\pmod{52}$ just below $2^{30}$. For each prime, $z=g^{(p-1)/52}$ with $g$ the
least primitive root modulo $p$, and the run at $(p,w)$ uses $q=z^w$. The coefficient vector modulo $p$ of an element of $\kk$ integral at $p$ is determined by its values at one root from each of its $6$ embeddings, $w=1,3,5,7,9,11$ (the root
$z^w$ and its images under $\{1,25,27,51\}$ give the same value), and an element of $\Kt$ by its values
at the $12$ roots $w=1,3,\dots,11$ and $41,43,\dots,51$, which are distinct modulo $13$. The residues of
the coefficients in the bases $\eta_1,\dots,\eta_6$ of $\kk$ ($\eta_j=\zeta_{13}^j+\zeta_{13}^{-j}$) and
$1,\zeta_{13},\dots,\zeta_{13}^{11}$ of $\Kt$ follow by solving Vandermonde-type systems.

Comparing the roots $z^w$ and $z^{25w}$ suggested a considerable saving.
For example, at one prime $192{,}713$ entries with third input $V$ differed in the
auxiliary bases. After normalization we observed agreement. Together with the
comparison at inverse roots this suggested reconstructing F over
$\kk=\Q(\zeta_{13})^+$ and R over $\Kt$. We used these fields in the reconstruction,
so membership in them follows from the exact representation of the output.
\subsection{Reconstruction}
For each coefficient, the residues at several primes are combined by the Chinese remainder theorem
and a rational number $a/b$ with $|a|,b\le\sqrt{M/2}$ is recovered by rational
reconstruction~\cite{WangGuyDavenport,MCA}, $M$ the product of the primes. Further primes are held out
and the reconstructed values are compared with the residues computed there.
\begin{itemize}[leftmargin=2em]
\item \emph{F-symbols}: $9$ primes at the $6$ roots, and $2$ held-out primes at all $12$ representatives of the inverse pairs of roots
($78$ runs). Every coefficient reconstructs; every value agrees with the held-out primes, whose
residues at $z^w$ and $z^{25w}$ also agree in every entry. The table has $328{,}727{,}941$ nonzero
coefficients in the basis $\eta_1,\dots,\eta_6$, with numerators and denominators of at most $99$ bits.
A preliminary probe of $200{,}000$ entries at $20$ primes found that $7$ primes suffice for all of them.
\item \emph{R-symbols and their inverses}: over $\Kt$, at the $12$ roots above, with heights at most
$47$ and $41$ bits.
\end{itemize}
The exact tables in the archive were reconstructed in this way from residues of the normal form
computed modulo each prime.

The residues from the pipeline of Section~\ref{sec:construction}, run at all $78$ (prime, root) pairs,
reconstruct to files identical byte for byte to the archived ones (\file{finish\_all.log}).

Rational reconstruction from finitely many primes is a heuristic step: it cannot by itself certify
that the fractions found are the values defined by the construction. Theorem~\ref{thm:main} is about
the reconstructed data, and its proof in Section~\ref{sec:verification} uses only the data files.

As an independent confirmation of the braided statements, the canonical R-symbols
$g^{YX}_Z\,R[X,Y,Z]\,(g^{XY}_Z)^{-1}$ of $(\pi^j\cdot F,\pi^j\cdot R)$ and of $(F,R)$ or $(F,R^{\mathrm{rev}})$
at the conjugate roots were compared directly, modulo three primes at all $24$ roots, with the results
above (\file{braid\_transport\_f4.py}).

\subsection{Other computations of associators}
Closed formulas include the $q$-Racah formula for $\mathfrak{sl}_2$ and the
formulas for $\mathfrak{so}(2p+1)_2$ of Ardonne, Finch and
Titsworth~\cite{ArdonneFinchTitsworth}. Ardonne and Slingerland~\cite{ArdonneSlingerland}
computed $q$-Clebsch--Gordan coefficients and $6j$-symbols for several rank $2$ examples,
including the multiplicity $2$ case $\mathfrak{su}(3)_3/\Z_3$, and Ardonne's Mathematica package
\texttt{alatc}~\cite{Alatc} computes F- and R-symbols from the quantum groups of all untwisted
affine Lie algebras. For multiplicity-free computations see SageMath~\cite{SageFMatrix},
Anyonica~\cite{VercleyenThesis} and AnyonWiki~\cite{AnyonWiki}.
Here multiplicities reach ten. Other large computations with multiplicities include
the work on Drinfeld centres by M\"aurer and Thiel~\cite{MaurerThiel} and, for the centre of the
Haagerup subfactor, by M\"aurer, Thiel and Vercleyen~\cite{MaurerThielVercleyen}, with
TensorCategories.jl~\cite{TensorCategoriesJl}. VerlindeDB~\cite{VerlindeDB} lists fusion rules and
modular data for type $F_4$. We are unaware of a previous table of F-symbols at level four.

\section{Comparing the two categories}\label{sec:limits}
The data define a braided fusion category over $\Kt$, with F-symbols over $\kk$ and the fusion rules of
$\CF$ (Theorem~\ref{thm:main}); with its spherical structure of positive dimensions it is a modular tensor
category whose dimensions, twists and $S$-matrix are those of $\CF$ (Proposition~\ref{prop:modular}),
and it has the autoequivalences and braidings of Theorem~\ref{thm:autoeq}.

There is a separate question of identification. We computed the cells from $\Uq$ modulo primes,
using the classical eigenvalue formula for the braiding on $V\otimes V$. To certify the identification
with $\CF$ by this route, one would still have to prove that the reconstructed values agree with
the characteristic-zero construction. For example, one could compare the two sets of F-symbols
in the same gauge on the blocks with third leg $V$ and compare the braidings on $V\otimes V$.
Lemma~\ref{lem:Hdetermines} would then give all F-symbols, and the hexagons and naturality on
summands of tensor powers would give the entire braiding. The agreement of the fusion rules,
dimensions, twists and $S$-matrix supplies evidence for the identification. We know of no
uniqueness theorem from those invariants in this case.

As a test of the method, the same programs applied to
$\cC(\mathfrak{so}(13),2)$ with the spinor as generator, produce F- and
R-symbols that agree exactly, up to an explicit gauge transformation, with the closed formulas of
Ardonne, Finch and Titsworth~\cite{ArdonneFinchTitsworth}\footnote{In arXiv:1608.03762v2 the tables of
F- and R-symbols are correct as printed. For the comparison the following equations are to be read
differently: in the fusion rules of Section~4.1, $\phi_i\otimes\psi_\pm=\psi_+\oplus\psi_-$; in~(12) the
summation index is $g$; the gauge law~(24) for R is $R_{ab}^c\mapsto g_{ba}^cR_{ab}^c/g_{ab}^c$, and the
second hexagon~(17) is~(16) for $(R_{ba}^c)^{-1}$; in~(18) the last factor is an entry of the inverse
F-matrix; in~(51) and~(52) the signs of $S_{\psi_\pm\psi_\pm}$ and $S_{\psi_\pm\psi_\mp}$ are reversed.
The printed R-symbols are the inverses of those in our convention.} and with the solution of SageMath's
F-matrix solver~\cite{SageFMatrix}.

To transfer Theorem~\ref{thm:autoeq} to $\CF$, we still need a tensor
equivalence between $\Tab$ and $\CF$. The vertex operator algebra argument
of~\cite{NikshychHexagon} proves braiding reversal for $\CF$ without
computing an associator or comparing the two categories.

\appendix
\section{The data files}\label{sec:data}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lr}
\toprule
field of F; of R & $\kk$ (degree 6); $\Kt$ (degree 12) \\
F-matrices; entries (including zeros) & $58{,}740$; $54{,}881{,}076$ \\
largest F-matrix; largest multiplicity & $465\times465$; $10$ \\
nonzero rational coefficients of F (basis $\eta_1,\dots,\eta_6$) & $328{,}727{,}941$ \\
largest numerator or denominator, F & $99$ bits \\
R-matrices; entries & $2{,}302$; $8{,}116$ \\
largest numerator or denominator, R; $R^{-1}$ & $47$ bits; $41$ bits \\
five-tuples with $\Hom(A\otimes B\otimes C\otimes D,E)\ne0$ & $1{,}030{,}051$ \\
\bottomrule
\end{tabular}
\medskip
\caption{Sizes of the data.}
\label{tab:sizes}
\end{table}

\subsection{Text format}
All text files are line oriented, with header lines starting with \texttt{\#} that state the field,
the basis and the conventions, list the objects (in the order of Table~\ref{tab:objects}), and give
the fusion multiplicities as lines \texttt{\# N X Y Z n}. The data lines are
\begin{verbatim}
F X Y W T | Z i j | Z' k l | e1 e2 e3 e4 e5 e6
R X Y Z | j i | b0 b1 ... b23
Rinv X Y Z | i j | b0 b1 ... b23
\end{verbatim}
meaning $F[X,Y,W,T]_{(Z,i,j),(Z',k,l)}=\sum_je_j\eta_j$, with $\eta_j=\zeta_{13}^j+\zeta_{13}^{-j}$ and
$\zeta_{13}=\zeta^4$, and $R[X,Y,Z]_{j,i}=\sum_kb_k\zeta^k$ (and the same for $R^{-1}$), with indices from
$0$ and coefficients integers or fractions \texttt{a/b} in lowest terms. The R-symbols lie in $\Kt$, so
only even powers of $\zeta$ occur; they are written in the basis of $\K$ so that the same verifiers read
them. Entries equal to zero are omitted, the lines are sorted by key, and the label sets of each matrix
are determined by the fusion rules. The $\eta_j$ form an integral basis of $\kk$; since
$1=-(\eta_1+\dots+\eta_6)$, the element $1$ is written \texttt{-1 -1 -1 -1 -1 -1}.

\subsection{Binary format}
The complete F-table is stored in a binary format (\file{fsym\_bin.py}), in two files of $6.50$ and
$6.45$ GB: a magic string, the length of a JSON header, the header (objects, conventions, and for each
block its key, row and column labels, byte offset and limb counts), and for each block the common
denominator $D$ of its coefficients, the signs, and the magnitudes $|a_kD|$ as little endian $32$-bit
limbs, row major. The coefficients are those of the basis $1,c_1,\dots,c_{11}$ of $\Lf$,
$c_k=\zeta^k+\zeta^{-k}$ (every entry lies in $\kk$), so that the verifiers read the table directly. A
reader returns any block either as exact fractions or reduced modulo a prime at a chosen root, without
reading the rest of the file, and \file{fsym\_k.py} prints chosen blocks, or the whole table, in the text
format above:
\begin{verbatim}
python3 fsym_k.py F4_4_F_part1.bin F4_4_F_part2.bin 0001,0001,0001,0001
\end{verbatim}

\subsection{Worked examples}

\begin{example}\label{ex:VVVV}
Take $X=Y=W=T=V=\ob{0001}$. Since $V\otimes V=\one\oplus V\oplus\ob{0002}\oplus\ob{0010}\oplus
\ob{1000}$ and each of these has $V$ in its tensor product with $V$ exactly once, the rows and
the columns of $F[V,V,V,V]$ are labelled by $(Z,0,0)$, $Z\in\{\ob{0000},\ob{0001},\ob{0002},
\ob{0010},\ob{1000}\}$, and the matrix is $5\times5$. Its first row is
\begin{verbatim}
F 0001 0001 0001 0001 | 0000 0 0 | 0000 0 0 | 1/2 0 0 0 1/2 0
F 0001 0001 0001 0001 | 0000 0 0 | 0001 0 0 | 1/2 0 0 0 1/2 0
F 0001 0001 0001 0001 | 0000 0 0 | 0002 0 0 | -1 -1 -1 -1 -1 -1
F 0001 0001 0001 0001 | 0000 0 0 | 0010 0 0 | -1 -1 -1 -1 -1 -1
F 0001 0001 0001 0001 | 0000 0 0 | 1000 0 0 | -1 -1 -1 -1 -1 -1
\end{verbatim}
So $F[V,V,V,V]_{(\one,0,0),(\one,0,0)}=\frac12(\eta_1+\eta_5)$, and the other entries of the first row
are $\frac12(\eta_1+\eta_5)$, $1$, $1$, $1$. In $\Lf$, $\eta_j=c_{4j}$ and $c_{20}=-c_6$, so
$\frac12(\eta_1+\eta_5)=\frac12(c_4-c_6)$; since $d_V=2+2c_2+2c_{10}$ and
$\frac12(c_4-c_6)(2+2c_2+2c_{10})=1$, this entry is $1/d_V$, as in Theorem~\ref{thm:main}(iii). At
$\zeta_{13}=e^{2\pi i/13}$ the matrix is approximately
\[
\begin{pmatrix}
0.136945 & 0.136945 & 1 & 1 & 1\\
1 & -0.521601 & 0.785500 & -1.525349 & 4.877810\\
1 & 0.107570 & 1.365971 & -1.087046 & -2.337893\\
1 & -0.208889 & -1.087046 & 1.582221 & -0.936273\\
1 & 0.667993 & -2.337893 & -0.936273 & 2.482147
\end{pmatrix},
\]
with $1/0.136945\approx7.302187=d_V$; the entries outside the first row have integer coefficients.

\end{example}

\begin{example}\label{ex:R}
The R-file contains, for $X=Y=V$,
\begin{verbatim}
R 0001 0001 0000 | 0 0 | 0 0 -1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
R 0001 0001 0001 | 0 0 | 0 0 0 0 0 0 0 0 0 0 0 0 0 0 -1 0 0 0 0 0 0 0 0 0
R 0001 0001 0002 | 0 0 | 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
R 0001 0001 0010 | 0 0 | -1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
R 0001 0001 1000 | 0 0 | 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 1 0 0 0
\end{verbatim}
that is $R[V,V,Z]=-\zeta^2,-\zeta^{14},\zeta^2,-1,\zeta^{20}$ for $Z=\one,V,\ob{0002},\ob{0010},\ob{1000}$.
Since $\zeta^{26}=-1$ these are $q^{-24},q^{-12},q^2,-1,-q^{-6}$, the eigenvalues of $c_{V,V}$ of
Section~\ref{sec:cells}, and one checks $\sum_Zd_ZR[V,V,Z]=q^{24}d_V=\theta_Vd_V$. For a multiplicity
space of dimension $2$, the block $R[V,\ob{0011},\ob{0011}]$ consists of four lines
\texttt{R 0001 0011 0011 | j i | ...}, $j,i\in\{0,1\}$; its product with $R[\ob{0011},V,\ob{0011}]$ is
$q^{-24}$ times the identity, as the balancing identity requires.
\end{example}

\section{Availability and reproduction}\label{sec:availability}

\subsection{Source package}
Extract the source ZIP and work in \file{anc/}. Run \texttt{python3 prepare.py} to join the
table fragments in \file{tables/}, verify the SHA-256 digests in \file{tables/manifest.json}
and write the files in Table~\ref{tab:deposit} to \file{deposit/}. This step also restores the
pivot choices used for comparison in the normal form calculation.
The programs are in \file{code/}. The original run logs are collected by filename in \file{logs.json}.

The two binary files of the complete F-table occupy $6.50$ and $6.45$ GB. We include
their digests and the code to regenerate them locally in part~(c) below. We call
these files and the uncompressed R-file the archive.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lll}
\toprule
file & content & size \\
\midrule
\file{F4\_4\_H\_normalform.txt.xz} & F with third leg $V$, over $\kk$; determines the table & 9.0 MB \\
\file{F4\_4\_R\_normalform.txt.xz} & R and $R^{-1}$, over $\Kt$ & 0.4 MB \\
\file{F4\_4\_invariants.txt} & $d_X$, $\theta_X$, $\tilde S$ exactly (Section~\ref{sec:modular}) & 0.02 MB \\
\bottomrule
\end{tabular}
\medskip
\caption{Data files of the deposit (formats in Section~\ref{sec:data}). The F-symbols with third leg
$V$ determine the whole table (Lemma~\ref{lem:Hdetermines}), which can be regenerated from them by the
pentagon recursion.}
\label{tab:deposit}
\end{table}

\subsection{Programs}
Table~\ref{tab:scripts} lists the programs. They require Python~3 with numpy; the construction also
uses scipy (sparse matrices), and \file{exact\_checks.py} uses mpmath. The versions used were
Python~3.14.8, numpy~2.5.3, scipy~1.18.1, sympy~1.14.0 and mpmath~1.4.1. The verifiers
\file{verify\_hex\_bin.py}, \file{pent\_reduced.py} and \file{pent\_exact\_subset.py} use only numpy and
the standard library, and share no code with the programs that produced the data apart from the
reader \file{fsym\_bin.py}.

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{p{0.40\linewidth}p{0.46\linewidth}l}
\toprule
program & role & section \\
\midrule
\multicolumn{3}{p{0.9\linewidth}}{\emph{Construction modulo one prime and one root} (\file{f4/}, called by \file{fields/direct\_f4.py})}\\
\file{rootsys.py}, \file{basic.py} & root data, Weyl and quantum dimensions, Kac--Walton fusion & \ref{sec:category} \\
\file{lin.py}, \file{qg.py} & linear algebra mod $p$; $\Uq$-modules, highest weight vectors & \ref{sec:modules} \\
\file{cells.py}, \file{check\_cells.py} & the cells; their relations at every base & \ref{sec:cells} \\
\file{pathmodel.py}, \file{objects.py} & path spaces and generators; idempotents $p_S$, auxiliary bases & \ref{sec:paths}--\ref{sec:gaugefix} \\
\file{hfamily.py}, \file{run\_h.py} & F-symbols with third leg $V$ & \ref{sec:H} \\
\file{recursion.py}, \file{run\_split.py} & the pentagon recursion & \ref{sec:recursion} \\
\file{rmatrix.py}, \file{run\_r.py} & R-symbols & \ref{sec:Rsym} \\
\multicolumn{3}{p{0.9\linewidth}}{\emph{Normal form, pipeline and reconstruction} (\file{fields/})}\\
\file{f4\_canon.py}, \file{torus.py} & the normal form (Section~\ref{sec:nfrule}) modulo $p$ & \ref{sec:nfrule} \\
\file{direct\_f4.py}, \file{reproduce.py} & the pipeline at one (prime, root); at all of them & \ref{sec:construction} \\
\file{f4\_full\_recon.py}, \file{direct\_R\_recon.py} & reconstruction of F over $\kk$ and of R over $\Kt$ & \ref{sec:reconstruction} \\
\file{fsym\_k.py}, \file{fsym\_bin.py} & readers and text output & \ref{sec:data} \\
\file{f4\_relabel\_exact.py} & exact relabellings & \ref{sec:autoeq} \\
\multicolumn{3}{p{0.9\linewidth}}{\emph{Verifiers} (\file{f4/})}\\
\file{verify\_hex\_bin.py} & exact hexagons and modular inverse checks & \ref{sec:verification} \\
\file{pent\_reduced.py} & pentagons with fourth object $V$, exactly; invertibility & \ref{sec:pentagon} \\
\file{pent\_exact\_subset.py} & pentagon on subsets, exactly & \ref{sec:pentagon} \\
\multicolumn{3}{p{0.9\linewidth}}{\emph{Checks of this paper} (\file{checks/})}\\
\file{exact\_checks.py} & objects, fusion graph, modular data, unit legs, $1/d_X$, exactly & \ref{sec:modular} \\
\file{s\_nondegenerate.py} & $\tilde S^2=\mathcal D^2\cdot\id$, exactly & \ref{sec:modular} \\
\file{four\_entries.py} & the two corners and their Galois relation & \ref{sec:four} \\
\file{edge\_stabilizer.py} & the kernel on simple objects & \ref{sec:autoeq} \\
\file{six\_squares.py} & six independent square classes & \ref{sec:unitarity} \\
\file{nf\_galois.py}, \file{r\_invariants.py} & Galois action on F; invariants of R & \ref{sec:fields} \\
\file{pseudo\_unitary.py} & character of $d_X$; $(F^{-1})_{11}=F_{11}$ modulo $p$ & \ref{sec:modularity} \\
\file{autoeq\_checks.py}, \file{nf\_witness.py} & automorphisms, M\"uger centre, transport of $R[X,X,Z]$; invariants $F_{ab}(F^{-1})_{ba}$ & \ref{sec:autoeq} \\
\multicolumn{3}{p{0.9\linewidth}}{\emph{Other} (\file{autoeq/}, \file{unitary/})}\\
\file{stab\_check.py}, \file{braid\_transport\_f4.py} & stabiliser of the normal form; transported R modulo $p$ & \ref{sec:autoeq} \\
\file{f4\_forms\_analyse.py}, \file{f4\_classes.py} & invariant Hermitian forms; square classes & \ref{sec:unitarity} \\
\multicolumn{3}{p{0.9\linewidth}}{\emph{Forms over the cubic field} (\file{f4-forms/})}\\
\file{relabel\_exact\_nf.py} & exact gauges for $\sigma_5$ with $\pi$, $\pi^3$, saved & \ref{sec:forms} \\
\file{descent\_u.py} & descent data, scalars $u_X$, braiding test & \ref{sec:forms} \\
\file{brauer.py}, \file{brauer.gp} & $u_X$ in $E$; signs, Hasse invariants, index (PARI/GP) & \ref{sec:forms} \\
\file{uvals\_gp.py}, \file{endo.gp}, \file{kforms.gp} & forms $\mathcal D[e]$; twisted forms over $\kk$ (PARI/GP) & \ref{sec:forms} \\
\bottomrule
\end{tabular}
\medskip
\caption{Programs in the source package. Paths in the table are relative to
\file{code/} except for the driver \file{reproduce.py} in \file{anc/}.}
\label{tab:scripts}
\end{table}

\subsection{Commands}
Run these commands in \file{anc/} after preparation, with Python assertions enabled.
Use Linux and Python~3.11 or later with numpy, scipy, sympy and mpmath. Part~(d) also uses PARI/GP.
Section numbers in the original logs and table headers refer to an earlier
draft. The normal form is now in Section~\ref{sec:nfrule}.

Timings below refer to the original runs on a shared $96$-core machine.

\emph{(a) Verifying the data.} For the short checks, including the stabiliser calculation, run
\begin{verbatim}
python3 reproduce.py small
\end{verbatim}
The short checks verify $\tilde S^2=\mathcal D^2\cdot\id$, the R-invariants,
the R-matrix tests of Section~\ref{sec:autoeq} and the minimality of $\kk$.
They also check the edge calculation in the proof of Theorem~\ref{thm:autoeq}
and the six square classes in Appendix~\ref{sec:unitarity}.

After part~(c), run
\begin{verbatim}
D=code/fields/data-large
B1=$D/F4_4_F_descended_part1.bin
B2=$D/F4_4_F_descended_part2.bin
R=$D/F4_4_R_descended.txt
python3 code/checks/exact_checks.py deposit/F4_4_R_normalform.txt.xz \
    $B1 $B2 inv.txt
cmp inv.txt deposit/F4_4_invariants.txt
python3 code/checks/four_entries.py $B2
python3 code/checks/nf_witness.py $B1 $B2
python3 code/checks/pseudo_unitary.py $R $B1 $B2
python3 code/f4/pent_exact_subset.py 0000,0001,1000,0004,2000 $B1 $B2 --jobs 2
python3 code/f4/verify_hex_bin.py $R $B1 $B2 --work workhex --jobs 2
python3 code/f4/pent_reduced.py $B1 $B2 --jobs 2
python3 reproduce.py lifts
\end{verbatim}
The last command verifies the gauges for $\pi^2$ at fixed $q$ and $\pi^3$ at $q^5$.
\file{exact\_checks.py} verifies the numerical identities used in Theorem~\ref{thm:main}(iii)
and the statements of Section~\ref{sec:modular}, and writes the invariants file, identical to the
deposited one ($50$ s, $0.5$ GB); \file{four\_entries.py} checks Section~\ref{sec:four} and the field calculation, and \file{nf\_witness.py} gives the monoidal obstructions of
Theorem~\ref{thm:autoeq} ($3$ s, $0.4$ GB); \file{pseudo\_unitary.py} checks the character property of the $d_X$ and the
identity of Lemma~\ref{lem:norm} ($30$ s, $0.7$ GB); \file{pent\_exact\_subset.py} proves the pentagon for the $1{,}585$
five-tuples from the listed objects ($85$ s, $0.9$ GB; with \texttt{maxdim=50} it is the run of
Section~\ref{sec:pentagon}, $21{,}721$ s with $2$ workers). \file{verify\_hex\_bin.py} proves both
hexagons and checks $RR^{-1}=1$ modulo $42$ primes ($8593$ s with $2$ workers) and ends with \texttt{CONCLUSION: both hexagon
equations hold exactly in K for all 58740 four-tuples \dots}. \file{pent\_reduced.py} proves
invertibility and the pentagons with fourth object $V$ and ends with \texttt{CONCLUSION: the pentagon
equation holds exactly in K for all 63841 five-tuples with fourth object 0001}
($39{,}892$ s with $2$ workers).

\emph{(b) One run of the pipeline} at $p=1073741189$, $q=z$:
\begin{verbatim}
python3 code/fields/direct_f4.py 1073741189 1 work --nproc 4
\end{verbatim}
This runs the construction of Section~\ref{sec:construction} and writes the residues of the whole F-table
and of R and $R^{-1}$ (at $q=z$ and $q=z^{-1}$) in the normal-form gauge, asserting that the normal-form
rule reproduces the stored choices. Measured: $305$ s with $4$ processes, $1.1$ GB (cells $6$ s, the
family with third leg $V$ $18$ s, the normal form $1$ s, the recursion $182$ s, export $39$ s, R $58$ s).
The residues agree with the archived table reduced at the same root in all $54{,}881{,}076$ entries.

\emph{(c) Regenerating the archive.} Allow at least $60$ GB of free space for the
residues, temporary files and archive. Start with a fresh extraction and run
\file{prepare.py} first.
\begin{verbatim}
python3 reproduce.py regenerate --jobs 4
python3 reproduce.py hash
\end{verbatim}
The driver runs (b) for the $78$ pairs of Section~\ref{sec:reconstruction}, one pair at
a time with four workers per pair. It then calls \file{f4\_full\_recon.py} and
\file{direct\_R\_recon.py} and checks the archive digests. The second command repeats
just the digest check. The original computation took about nine hours with two pairs
at a time. Its two reconstructions agreed byte for byte (\file{finish\_all.log}).

\emph{(d) Forms over the cubic field.} After part~(c), run
\begin{verbatim}
python3 reproduce.py forms
cd code/f4-forms
R=../../deposit/F4_4_R_normalform.txt.xz
python3 descent_u.py data/h_pi1_a5.pkl data/h_pi3_a5.pkl $R data
python3 brauer.py data/u_values.pkl brauer.gp && gp -q brauer.gp
python3 uvals_gp.py data/u_values.pkl uvals.gp && gp -q endo.gp
gp -q kforms.gp
python3 fusion_facts.py $R
\end{verbatim}
The driver proves the two gauge identities of Lemma~\ref{lem:twisted} (about $8.5$ minutes
per gauge). The remaining programs compute the scalars $u_X$, the Hasse invariants
and indices, the endomorphism algebras of Proposition~\ref{prop:endo}, the real forms
and the fusion rules. See the entries \file{forms\_*.log} in \file{logs.json}.

\section{Other forms and their endomorphism algebras}\label{sec:otherforms}
We have seen which forms over $E$ become split over $\Kt$.
What changes if we allow the splitting field to vary?
All forms of the fusion category over $E$ are described as follows. For $e\in E^\times$ let $\psi_e$ be
the quadratic character of $E(\sqrt e)$, $\chi[e]=\chi_1+2\psi_e$, $\mathcal D[e]$ the form of
$\mathcal A_{\overline\Q}$ over $E$ with character $\chi[e]$ (Proposition~\ref{prop:forms}(a)), and $M_e$ the
fixed field of $\ker\chi[e]$. Here $u_X=u^{(1)}_X$; the ratios of these scalars to the previously displayed values, $u^{(1)}_X/u^{(3)}_X$, are squares in $E$
(\file{endo.gp}), so $u^{(3)}_X$ gives the same quaternion algebras.

\begin{proposition}\label{prop:endo}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $e\mapsto\mathcal D[e]$ is a bijection from $E^\times/E^{\times2}$ to the forms of $\mathcal A_{\overline\Q}$ over
$E$, with $\mathcal D[13]=\mathcal D_3$. $M_e$ is a cyclic quartic extension of $E$ containing $\kk$, and
$\mathcal D[e]\otimes_EF$ is split if and only if $F\supseteq M_e$. $M_e=\Kt$ exactly for $e\in\{1,13\}$, and
these are the only $e$ for which $M_e$ is unramified outside $13$ and $\infty$; $M_{-1}=\Q(\zeta_{52})^+$.
\item $\mathcal D[e]$ has seven simple objects: the unit, with endomorphism algebra $E$; one object for each
$\pi$-orbit of size four, with endomorphism algebra $M_e$; and for each
$X\in\{\ob{0002},\ob{0011},\ob{0101}\}$ an object $S_X$ whose endomorphism algebra is the division algebra
in the class of the quaternion algebra $(-e,u_X)_E$ (with $S_X\otimes_E\overline\Q$ equal to $X\oplus X$ or
$X$). The local invariant of $(-e,u_X)_E$ is $\tfrac12$ at a real place $v$ exactly when $e(v)>0$ and
$u_X(v)<0$; it is $0$ at the prime above $13$; at a prime $\mathfrak q\nmid26$ it is $\tfrac12$ exactly when
$v_{\mathfrak q}(e)$ is odd and $u_X$ is not a square modulo $\mathfrak q$; at $2$ it is fixed by reciprocity.
\item $[(-e,u_{\ob{0101}})_E]=[(-e,u_{\ob{0002}})_E]+[(-e,u_{\ob{0011}})_E]$ in $\mathrm{Br}(E)$, so the number of
$X$ with $\End(S_X)=E$ is $0$, $1$ or $3$, and all three cases occur. It is $3$ if and only if $e$ is totally
negative and every $u_X$ is a square modulo every $\mathfrak q\nmid26$ at which $v_{\mathfrak q}(e)$ is odd.
For example $\mathcal D[-1]$, split by $\Q(\zeta_{52})^+$, has only commutative endomorphism algebras:
$E$ for four simple objects and $\Q(\zeta_{52})^+$ for three.
\item $\mathcal D[e]$ admits a braiding if and only if $e=13$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Every lift of $\varepsilon$ is $\chi_1+2\psi$, and Kummer theory identifies the $\psi$ with
$E^\times/E^{\times2}$; $\chi_3=3\chi_1=\chi_1+2\psi_{13}$, since $\kk=E(\sqrt{13})$. Since $\chi[e]$ is odd off
$\mathrm{Gal}(\overline\Q/\kk)$, it is surjective with kernel inside $\mathrm{Gal}(\overline\Q/\kk)$. Over
$F\supseteq M_e$ the character vanishes and the form becomes $\mathcal A_F$; conversely the orbit objects
need $M_e\subseteq F$. At a prime $\mathfrak q\nmid13$, $\chi_1$ is unramified, so $\chi[e]$ is ramified exactly
when $\psi_e$ is. As $E$ has class number one, $\psi_e$ is unramified outside $\{2,13,\infty\}$ exactly for
$e$ in the group generated by $-1$, the fundamental units, $2$ and a generator of the prime above $13$, and
among these only $1$ and $13$ give $\psi_e$ unramified at $2$ ($2$ is inert in $E$, so an odd power of $2$
ramifies; for the others, \file{endo.gp}). At a real place
$\chi[e](c_v)=2+2\psi_e(c_v)$, which vanishes for $e=-1$, so $M_{-1}$ is the real cyclic quartic extension of $E$
in $\Kt(i)=\Q(\zeta_{52})$.

(b) For $e\notin\{1,13\}$ take $M=\Kt(\sqrt e)$, with $\mathrm{Gal}(M/E)=\langle\tilde s\rangle\times\langle r\rangle$,
$\tilde s|_{\Kt}=s$, $\tilde s(\sqrt e)=\sqrt e$, $r$ fixing $\Kt$. The datum $\tilde s\mapsto\Psi_1$,
$r\mapsto$ the $r$-semilinear autoequivalence acting by $\pi^2$ with the gauge of $\Psi_1^2$ (entries in
$\kk$) has commuting generators, and both $\Psi_1^4$ and the square of the second act on a fixed $X$ by
$u_X$. So the algebra of the proof of Proposition~\ref{prop:forms}(b) becomes
$(\Kt/E,s,u_X)\otimes_E(e,u_X)_E$, of class $[(-1,u_X)_E]+[(e,u_X)_E]=[(-e,u_X)_E]$, because $B_X$ and
$(-1,u_X)_E$ have the same local invariants. The local rule is that of the Hilbert symbol: $u_X$ is a unit
away from $2$ and $13$, and a square in the completion at the prime above $13$ (\file{endo.gp}).

(c) $N_{\ob{0002}\,\ob{0011}}^{\ob{0101}}=3$. The $\kk$-linear autoequivalence acting by $\pi^2$ with the gauge
of $\Psi_1^2$ acts on this space by a matrix $g$ with $g^2=(u_{\ob{0002}}u_{\ob{0011}}/u_{\ob{0101}})\,I_3$, so
this ratio is a square in $\kk$ (its cube is $\det(g)^2$); it is a square in $E$ (\file{endo.gp}), which gives
the relation. Every real place has some $u_X<0$, which gives the criterion; the three cases occur for
$e=1$, $e=-\vartheta^2-\vartheta+3$ (a fundamental unit) and $e=-1$ (\file{endo.gp}).

(d) A braiding on $\mathcal D[e]$ is $c$ or $c^{\mathrm{rev}}$ invariant under the descent datum, that is every
$\gamma$ acts by the braided lift, $\chi[e]=\chi_3$ (Proposition~\ref{prop:braidedforms}(a)).
\end{proof}

So among all forms over $E$ two properties single out $\Kt$ and $\mathcal D_3$: $\Kt$ is the only splitting field
$M_e$ unramified outside $13$ and $\infty$, and $\mathcal D_3$ is the only form with a braiding; the
quaternion endomorphism algebras are forced for the braided form, but not for the fusion category. The
twisted forms over $\kk$ behave in the same way, with $(d,u_X)_\kk$ in place of $(-e,u_X)_E$; an enumeration
of the totally real quadratic extensions of $\kk$ of small conductor, and the split patterns for all
$\{2,13,\infty\}$-units $e$, are in \file{f4-forms/} (\file{kforms.gp}, \file{endo.gp}).

\emph{Real forms.} Let $\iota_b$, $1\le b\le6$, be the real place of $\kk$ with
$\zeta_{13}+\zeta_{13}^{-1}\mapsto2\cos(2\pi b/13)$; it gives the data at $q=\zeta^w$ for $w\equiv\pm b\pmod{13}$.
Over $\mathbb R$ the category $\mathcal A\otimes_{\iota_b}\C$ has two forms, classified by
$H^1(\mathrm{Gal}(\C/\mathbb R),\{1,\Phi\})=\Z/2$: the split form $\mathcal A\otimes_{\iota_b}\mathbb R$, and the form
$\mathcal A^{(\Kt)}\otimes_{\iota_b}\mathbb R$ in which complex conjugation acts by $\Phi$. In the second form, complex conjugation and $\Phi$ each reverse the braiding
by~\eqref{eq:reverseR} and Theorem~\ref{thm:autoeq}, so their composite preserves it.
The unit has endomorphism algebra $\mathbb R$, the six objects over the
$\pi^2$-pairs have $\C$, and a fixed $X$ has $\mathbb H$ if $u_X(\iota_b)<0$ and $\mathbb R$ otherwise:
\[
\begin{array}{c|c|ccc}
b & \text{place of }E & \ob{0002} & \ob{0011} & \ob{0101}\\\hline
1,5 & \vartheta\approx0.274 & \mathbb H & \mathbb R & \mathbb H\\
2,3 & \vartheta\approx1.377 & \mathbb R & \mathbb H & \mathbb H\\
4,6 & \vartheta\approx-2.651 & \mathbb H & \mathbb H & \mathbb R
\end{array}
\]
At $b=1,5$ the descent scalar for the square of the antilinear braided
autoequivalence is negative on $\ob{0002}$ and $\ob{0101}$ and positive
on $\ob{0011}$.

\section{Unitarity and the cost of an orthogonal gauge}\label{sec:unitarity}

\subsection{Two different kinds of evidence}
In the conventions of Rowell's survey, where the form is normalised by short roots of squared length $2$,
$q^2$ is a primitive $\ell$-th root of unity and the alcove is $(\lambda+\rho,\theta)<\ell$, the
category $\cC(\mathfrak g,\ell,q)$ is unitary when the lacing number $m$ divides $\ell$ and
$q=e^{\pi i/\ell}$, by results of Wenzl~\cite{Wenzl} and Xu~\cite{Xu}, as stated
in~\cite[Section~4]{Rowell}. For $\CF$ we have $\ell=26$, $m=2$ and $q=e^{\pi i/26}=\zeta$, so $\CF$ is
unitary at the embedding $\zeta=e^{2\pi i/52}$ used throughout.

\begin{remark}
A unitary structure on skeletal data is a family of positive definite Hermitian forms $G^{XY}_Z$ on the
multiplicity spaces for which every F-matrix is an isometry between the Gram matrices of the two
bases of $\Hom(X\otimes Y\otimes W,T)$ built from them. With the normal form, $G$ can be computed from
the F-symbols with third leg $V$; reconstructed over $\kk$, its entries have at most $47$ bits. The
isometry identity was checked on all $58{,}740$ blocks modulo two (prime, root) pairs, and the reconstructed forms
appear positive definite on all $2{,}271$ multiplicity spaces without a unit leg exactly at the
two real embeddings represented by $q=\zeta,\zeta^5$ in the numerical calculation.
At the other four embeddings between $520$ and $549$ of the computed forms
are indefinite. We used $256$-bit numerical eigenvalues
(\file{unitary/f4\_forms\_analyse.py}). These calculations do not prove
unitarity for $\Tab$.

\end{remark}

\subsection{A lower bound from six two-by-two matrices}
There is an arithmetic cost to asking that the F-matrices be real orthogonal.
We can bound it without using the candidate Hermitian forms.

\begin{proposition}\label{prop:squares}
A number field over which the F-table of $\Tab$ can be made real orthogonal
has degree at least $384$ over $\Q$.
\end{proposition}

\begin{proof}
Take a two-by-two F-matrix $M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
in which all four trivalent spaces for each entry are one-dimensional.
Use lexicographic order of the intermediate Dynkin labels on both sides.
The product
\[
                  I(M)=M_{11}(M^{-1})_{11}=\frac{ad}{ad-bc}
\]
is unchanged by row and column rescaling. Here $11$ denotes the first row
and first column. If $M$ is orthogonal, $I(M)=a^2$.
We exhibit six such invariants with independent square classes in $\kk$.

For each column of the following table reduce $\zeta_{13}$ to $z$ in
$\F_p$, with $(p,z)$ given in the heading. Each $z$ has order $13$.
The determinants and the invariants are units at all six places.
Write $0$ for a nonzero square and $1$ for a nonsquare.
\[
\begin{array}{ccc|cccccc}
 X&Y&T&(79,64)&(53,16)&(53,44)&(53,15)&(53,28)&(53,24)\\ \hline
 \ob{0001}&\ob{0001}&\ob{0011}&1&0&0&0&0&0\\
 \ob{0002}&\ob{0001}&\ob{0012}&0&1&0&1&0&0\\
 \ob{0002}&\ob{0002}&\ob{2000}&0&1&1&1&1&1\\
 \ob{0002}&\ob{0003}&\ob{2000}&0&0&0&1&0&0\\
 \ob{0002}&\ob{0004}&\ob{1010}&1&1&0&0&1&1\\
 \ob{0002}&\ob{0012}&\ob{1000}&1&1&1&0&1&0
\end{array}
\]
The entry in each column is the bit for $I(F[X,Y,V,T])$.
These are just six blocks of the small table
(\file{six\_squares.py}). The bit matrix is invertible over $\F_2$.
Thus no nonempty product of the six invariants can be a square in $\kk$,
since it would reduce to a square in every column. Adjoining all six square
roots has degree $2^6$ over $\kk$ by elementary Kummer theory. Every field
of an orthogonal table contains $\kk$ by Theorem~\ref{thm:main}(v) and
contains all six square roots, giving $6\cdot2^6=384$.
\end{proof}

\section*{Acknowledgements}
The computations, the verification programs and the text of this paper were produced by AI systems
(Claude, by Anthropic) directed by Kim Morrison. OpenAI Codex assisted with the
revision, including the exposition, additional calculations, verification scripts
and packaging.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{VerlindeDB}
\emph{{VerlindeDB}: a list of low(ish) rank {V}erlinde categories},
  \url{https://verlindedb.github.io/}, Site source at commit 5aed33f
  (2026-02-11), accessed 2026-11-14; no authors are named on the site.

\bibitem{SageFMatrix}
Willie Aboumrad, \emph{Quantum computing with anyons: an {$F$}-matrix and braid
  calculator}, 2022.

\bibitem{Andersen92}
Henning~Haahr Andersen, \emph{Tensor products of quantized tilting modules},
  Comm. Math. Phys. \textbf{149} (1992), no.~1, 149--159.

\bibitem{AndersenParadowski}
Henning~Haahr Andersen and Jan Paradowski, \emph{Fusion categories arising from
  semisimple {L}ie algebras}, Comm. Math. Phys. \textbf{169} (1995), no.~3,
  563--588.

\bibitem{Alatc}
Eddy Ardonne, \emph{alatc: affine-lie-algebra-tensor-category, a {M}athematica
  package},
  \url{https://github.com/ardonne/affine-lie-algebra-tensor-category}, 2025,
  Last update 2025-04-28 (commit c885a37), accessed 2026-11-14.

\bibitem{ArdonneFinchTitsworth}
Eddy Ardonne, Peter~E. Finch, and Matthew Titsworth, \emph{Classification of
  metaplectic fusion categories}, Symmetry \textbf{13} (2021), no.~11, 2102.

\bibitem{ArdonneSlingerland}
Eddy Ardonne and Joost~K. Slingerland, \emph{Clebsch--{G}ordan and
  6j-coefficients for rank 2 quantum groups}, J. Phys. A \textbf{43} (2010),
  no.~39, 395205.

\bibitem{BakalovKirillov}
Bojko Bakalov and Alexander Kirillov, Jr., \emph{Lectures on tensor categories
  and modular functors}, University Lecture Series, vol.~21, American
  Mathematical Society, Providence, RI, 2001.

\bibitem{Bourbaki}
Nicolas Bourbaki, \emph{Lie groups and {L}ie algebras. {C}hapters 4--6},
  Elements of Mathematics, Springer-Verlag, Berlin, 2002, Translated from the
  French by Andrew Pressley.

\bibitem{NikshychHexagon}
{Dmitri Nikshych (contributor)}, \emph{A holomorphic vertex operator algebra of
  central charge 32 and braiding reversal for {$F_4$} at level 4}, 2026,
  Hexagon, 21 December 2026, \url{https://hexagonmath.org/abs/2612.05670v1}.

\bibitem{DGNO}
Vladimir Drinfeld, Shlomo Gelaki, Dmitri Nikshych, and Victor Ostrik, \emph{On
  braided fusion categories. {I}}, Selecta Math. (N.S.) \textbf{16} (2010),
  no.~1, 1--119, arXiv:0906.0620.

\bibitem{EdieMichell}
Cain Edie-Michell, \emph{Auto-equivalences of the modular tensor categories of
  type {$A$}, {$B$}, {$C$} and {$G$}}, Adv. Math. \textbf{402} (2022), Paper
  No. 108364, With an appendix by T. Gannon; arXiv:2002.03220.

\bibitem{EtingofGelakiDescent}
Pavel Etingof and Shlomo Gelaki, \emph{Descent and forms of tensor categories},
  Int. Math. Res. Not. IMRN (2012), no.~13, 3040--3063, Numbering of results as
  in arXiv:1102.0657v2.

\bibitem{EGNO}
Pavel Etingof, Shlomo Gelaki, Dmitri Nikshych, and Victor Ostrik, \emph{Tensor
  categories}, Mathematical Surveys and Monographs, vol. 205, American
  Mathematical Society, Providence, RI, 2015.

\bibitem{ENO}
Pavel Etingof, Dmitri Nikshych, and Viktor Ostrik, \emph{On fusion categories},
  Ann. of Math. (2) \textbf{162} (2005), no.~2, 581--642.

\bibitem{Finkelberg}
Michael Finkelberg, \emph{An equivalence of fusion categories}, Geom. Funct.
  Anal. \textbf{6} (1996), no.~2, 249--267.

\bibitem{Galindo}
C{\'e}sar Galindo, \emph{On split forms of fusion categories}, 2026,
  arXiv:2608.23743.

\bibitem{Gannon}
Terry Gannon, \emph{The automorphisms of affine fusion rings}, Adv. Math.
  \textbf{165} (2002), no.~2, 165--193, arXiv:math/0002044.

\bibitem{Humphreys}
James~E. Humphreys, \emph{Introduction to {L}ie algebras and representation
  theory}, Graduate Texts in Mathematics, vol.~9, Springer-Verlag, New York,
  1972.

\bibitem{Jantzen}
Jens~Carsten Jantzen, \emph{Lectures on quantum groups}, Graduate Studies in
  Mathematics, vol.~6, American Mathematical Society, Providence, RI, 1996.

\bibitem{KacBook}
Victor~G. Kac, \emph{Infinite-dimensional {L}ie algebras}, third ed., Cambridge
  University Press, Cambridge, 1990.

\bibitem{KacPeterson}
Victor~G. Kac and Dale~H. Peterson, \emph{Infinite-dimensional {L}ie algebras,
  theta functions and modular forms}, Adv. in Math. \textbf{53} (1984), no.~2,
  125--264.

\bibitem{KazhdanLusztigI}
D.~Kazhdan and G.~Lusztig, \emph{Tensor structures arising from affine {L}ie
  algebras. {I}}, J. Amer. Math. Soc. \textbf{6} (1993), no.~4, 905--947.

\bibitem{KazhdanLusztigII}
\bysame, \emph{Tensor structures arising from affine {L}ie algebras. {II}}, J.
  Amer. Math. Soc. \textbf{6} (1993), no.~4, 949--1011.

\bibitem{KazhdanLusztigIII}
\bysame, \emph{Tensor structures arising from affine {L}ie algebras. {III}}, J.
  Amer. Math. Soc. \textbf{7} (1994), no.~2, 335--381.

\bibitem{KazhdanLusztigIV}
\bysame, \emph{Tensor structures arising from affine {L}ie algebras. {IV}}, J.
  Amer. Math. Soc. \textbf{7} (1994), no.~2, 383--453.

\bibitem{MacLane}
Saunders Mac~Lane, \emph{Categories for the working mathematician}, second ed.,
  Graduate Texts in Mathematics, vol.~5, Springer-Verlag, New York, 1998.

\bibitem{TensorCategoriesJl}
Fabian M{\"a}urer, \emph{{TensorCategories.jl}},
  \url{https://github.com/TensorCategories/TensorCategories.jl}, 2026, Version
  0.8.0 (commit c820a48, 2026-11-09), Zenodo doi:10.5281/zenodo.24081897;
  accessed 2026-11-14.

\bibitem{MaurerThiel}
Fabian M{\"a}urer and Ulrich Thiel, \emph{Computing the center of a fusion
  category}, 2024.

\bibitem{MaurerThielVercleyen}
Fabian M{\"a}urer, Ulrich Thiel, and Gert Vercleyen, \emph{F-symbols and
  {R}-symbols for the {D}rinfeld center of the {H}aagerup subfactor}, 2026.

\bibitem{MorrisonSnyderThurston}
Kim Morrison, Noah Snyder, and Dylan~P. Thurston, \emph{Towards the quantum
  exceptional series}, 2024, arXiv:2402.03637.

\bibitem{Rowell}
Eric~C. Rowell, \emph{From quantum groups to unitary modular tensor
  categories}, Representations of algebraic groups, quantum groups, and {L}ie
  algebras, Contemp. Math., vol. 413, American Mathematical Society,
  Providence, RI, 2006, pp.~215--230.

\bibitem{Stasheff}
James~Dillon Stasheff, \emph{Homotopy associativity of {$H$}-spaces. {I}},
  Trans. Amer. Math. Soc. \textbf{108} (1963), no.~2, 275--292.

\bibitem{VercleyenThesis}
Gert Vercleyen, \emph{On low-rank multiplicity-free fusion categories}, Ph.D.
  thesis, 2024.

\bibitem{AnyonWiki}
Gert Vercleyen and Joost Slingerland, \emph{{AnyonWiki}},
  \url{https://anyonwiki.github.io/}, 2023, Version 1.0.2, Zenodo,
  doi:10.5281/zenodo.15863113; site source at commit 25147de (2026-09-03),
  accessed 2026-11-14.

\bibitem{MCA}
Joachim von~zur Gathen and J{\"u}rgen Gerhard, \emph{Modern computer algebra},
  third ed., Cambridge University Press, Cambridge, 2013.

\bibitem{Walton90a}
Mark~A. Walton, \emph{Algorithm for {WZW} fusion rules: a proof}, Phys. Lett. B
  \textbf{241} (1990), no.~3, 365--368.

\bibitem{Walton90b}
\bysame, \emph{Fusion rules in {W}ess--{Z}umino--{W}itten models}, Nuclear
  Phys. B \textbf{340} (1990), no.~2-3, 777--790.

\bibitem{WangGuyDavenport}
Paul~S. Wang, M.~J.~T. Guy, and J.~H. Davenport, \emph{P-adic reconstruction of
  rational numbers}, ACM SIGSAM Bull. \textbf{16} (1982), no.~2, 2--3.

\bibitem{Wenzl}
Hans Wenzl, \emph{{$C^*$} tensor categories from quantum groups}, J. Amer.
  Math. Soc. \textbf{11} (1998), no.~2, 261--282.

\bibitem{Xu}
Feng Xu, \emph{Standard {$\lambda$}-lattices from quantum groups}, Invent.
  Math. \textbf{134} (1998), no.~3, 455--487.

\end{thebibliography}
\end{document}